\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\M}{\mathsf M}
\newcommand{\T}{\mathsf T}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Avg}{\operatorname{Avg}}
\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\Mo}{\operatorname{No}}

\title[An eighth-root law for evolutionary trees]{An eighth-root law for evolutionary trees\\ with branch lengths that vary from site to site}
\author{Chris Ozols}
\date{January 5, 2027}

\begin{document}

\begin{abstract}
Letters change along the branches of an unrooted binary tree, whose leaves are species, by one known time-reversible rule with positive rates, starting in equilibrium. At each site, independently, the vector of all branch lengths is drawn from one joint law. It is arbitrary, except that each length stays within the fraction $\eta$ of its nominal length. Nominal lengths are at most $b$, and at least $a$ on internal branches, where $0<a\le b$. We call $\eta$ safe if two different topologies never give exactly the same probabilities of all leaf patterns, for any number of species. For four letters and every rule that passes three explicit tests, every $\eta\le c\,a^{1/8}$ is safe. For small $a$ and $\eta=C a^{1/8}$, and for every number $n\ge4$ of species, three different topologies that join the same four groups of species can have exactly the same pattern probabilities. The four-letter rules that fail the tests have measure zero, but they include the named models JC, K2P, K3P, F81, HKY and TN93. For every time-reversible rule with positive rates on two or more letters, every $\eta\le c\sqrt a$ is safe. The constants are positive, depend only on the rule and $b$, and are not computed. That variation of branch lengths can hide a tree was known. The theorems have been proved in Lean~4. The question and the proofs were found by AI systems, see Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{Question and answer}
Biologists infer the family tree of species from aligned molecular sequences. Each position, called a \emph{site}, shows one letter for every species, for example one of the four letters of DNA. Letters change by chance along the branches. A \emph{rule} gives the rates at which letters replace each other, and the \emph{length} of a branch measures the amount of change on it. The \emph{topology} is the branching pattern without the lengths.

Many methods assume that a branch has the same length at all sites. But the pace of change can vary from site to site, separately on each branch. It has been known since 1994 that different topologies can then give exactly the same data~\cite{SSH94}, even if the variation is small and the rule is known~\cite{Par26,Vu27}. In this case no amount of data and no method can decide between them. So one wants to know how much variation is harmless. We ask how this amount depends on the lengths of the internal branches, those that do not end at a species.

Each branch has a \emph{nominal length}, at most $b$, and at least $a$ on internal branches. At each site, independently, the actual lengths of all branches are drawn from one joint law. It is arbitrary, except that each actual length differs from the nominal one by at most the fraction $\eta$ of it. The rule is known, time-reversible, the same on the whole tree and has positive rates, and letters start in equilibrium. The data are the exact probabilities of all leaf patterns. We call $\eta$ \emph{safe} if two different topologies never have the same data, for any number of species.

For four letters and every rule that passes three explicit tests, the largest safe $\eta$ has the order $a^{1/8}$ (Theorem~\ref{thm:sharp}). Every $\eta\le c\,a^{1/8}$ is safe. For small $a$ and $\eta=C a^{1/8}$ three topologies can have the same data, for every number $n\ge4$ of species. For every rule on any number of letters, every $\eta\le c\sqrt a$ is safe (Theorem~\ref{thm:sqrt}). The constants depend on the rule and $b$, not on the number of species.

\subsection*{Which rules are covered}
Almost every four-letter rule passes the tests (Theorem~\ref{thm:tests}), but the best known special models do not. The models of Jukes and Cantor (JC), of Felsenstein (F81) and of Kimura with two parameters (K2P) have a repeated nonzero rate. Kimura's model with three parameters (K3P) and the models of Hasegawa, Kishino and Yano (HKY) and of Tamura and Nei (TN93) have a product of eigenvectors with mean zero. The reasons are given in Section~\ref{sec:results}. So the eighth-root law is about the general time-reversible model with generic parameters. For a rule with a repeated nonzero rate much more is true, and known: no $\eta<1$ can hide the tree~\cite{Lak87,ARS12,CS17,Vu27}. We recall the short argument in Section~\ref{sec:results}.

\subsection*{What was known in more detail}
Without variation the pattern probabilities determine the topology~\cite{Cha96}. Wu and Susko~\cite{WuS09} proposed the model used here, with independent and identically distributed vectors of branch lengths, as a general model of \emph{heterotachy}, the change of site rates over the tree.

That variation can hide a tree is known. Steel, Sz\'ekely and Hendy~\cite{SSH94} showed it for the symmetric two-letter rule, with one random speed for all branches at a site (see~\cite[Section~3.6]{Ste11}). Matsen and Steel~\cite{MS07} showed for the same rule that two sets of branch lengths on one tree can imitate a tree of another topology exactly. \v{S}tefankovi\v{c} and Vigoda~\cite{SV07} gave explicit ambiguous mixtures for this rule. They proved that such mixtures also exist for the three-parameter model of Kimura, for almost all choices of its rates, and that there are none for JC and K2P. A draft of December~2026~\cite[Section~4]{Par26} has, for each number of letters, a reversible rule with positive rates for which all topologies on a fixed set of species can have the same pattern law, again with one random speed at each site. The speeds can be as close to one as one likes if the internal branches are short enough, but the draft states no relation between the two. Vu-Le~\cite{Vu27} showed, for a known four-letter rule and under a model with gene genealogies, that all three topologies on four species can have the same pattern law, with speeds as close to one as one likes.

For the symmetric two-letter rule and four species there are also bounds that relate the variation to the lengths. By~\cite[Lemma~18]{SV07} a linear test identifies the tree if the parameters of all branches lie in one explicit interval. A draft of November~2026~\cite{Cfn26} determines exactly when all three topologies can agree, if the pendant branches vary in one common interval and the internal lengths have a lower bound. This gives a square-root law for that case, a consequence that the draft does not state. It says nothing about pairs of topologies, more species or other rules.

There are also positive results. Mossel and Roch~\cite{MR13} proved that large enough trees can be identified if one unknown random speed multiplies all branches at a site, for the symmetric rule on any number of letters, under assumptions on the branch lengths and on the law of the speed. This does not contradict Theorem~\ref{thm:sharp}(b), in which the branches vary separately and the tests exclude the symmetric rule. Mixtures with a bounded number of classes are studied in~\cite{MMS08,RS12,MR12,KS26}. If each site has its own branch lengths without any common law, no method is consistent for the symmetric two-letter rule, but for JC there is one~\cite[Theorem~1]{Ste11}.

\subsection*{Idea of the proofs}
\emph{Four species.} Let a tree join the species $1,2$ and $3,4$ by a middle branch of length $s\ge a$. The $256$ pattern probabilities carry the same information as $256$ means, one for each choice $z=(i,j,k,l)$ of four eigenvectors of the rule. The eigenvectors decay at the rates $\lambda_0=0,\lambda_1,\lambda_2,\lambda_3$, and the mean with label $z$ is
\[
e^{-(\lambda_iu_1+\lambda_ju_2+\lambda_ku_3+\lambda_lu_4)}
\]
times a function of $s$, where $u_1,\dots,u_4$ are the lengths of the pendant branches. If these lengths vary by the relative amount $\eta$, the mean is multiplied by a factor. At order $\eta^e$ this factor is a polynomial of degree $e$ in the four rates $\lambda_i,\lambda_j,\lambda_k,\lambda_l$. So a weighted sum of the means, with weights that give zero on all polynomials of degree at most seven in these rates, cancels all effects of the pendant branches through the seventh power of $\eta$. The middle branch multiplies the mean with label $z$ by about $1+sA_z$. Test~3 says that the relevant part of $A_z$ is not such a polynomial. So some weighted sum of this kind still shows the middle branch at first order in $s$. If two topologies have the same data, this leads to $a\le C\eta^8$.

At the eighth power there is enough freedom to hide the middle branch. As there are only four rates, every function of $z$ is a polynomial in the four rates with degree at most three in each. A short computation (Lemma~\ref{lem:span}) shows that a weighted sum that tells the three topologies apart cannot vanish on all polynomials of degree at most eight. Therefore small random changes of the pendant branches can imitate every effect that distinguishes the topologies. The cost is a change of the probabilities of order $a/\eta^8$. If this is small enough, all probabilities stay positive, and the three topologies have the same data.

\emph{Many species.} A match for four species carries over to more species if each leaf is replaced by a group of species. This is known~\cite{ARS12}. The guarantee is harder. A vertex inside a tree can be far from all leaves, at a distance that grows like the logarithm of the number of species, and the variation adds up along the way. So single leaves are not enough. But two different trees have common subtrees, for example single leaves. From the letters at the leaves of a common subtree we build a measurement of the hidden letter at its top. Its mean is right up to an error that does not depend on the size of the subtree, because several readings along a path are combined such that their errors cancel to higher order. With an error of order $\eta$ this leads to Theorem~\ref{thm:sqrt}. For Theorem~\ref{thm:sharp}(a) the error is reduced to the order $\eta^8$, except for a part that acts like a variation of a pendant branch and is canceled by the weights. A counting argument finds four common subtrees, at a bounded distance from each other, that the two trees join in different ways.

\subsection*{Plan}
Section~\ref{sec:results} states the results and their limits, and Section~\ref{sec:tools} collects simple tools. Section~\ref{sec:match} proves Theorem~\ref{thm:sharp}(b) and uses only Section~\ref{sec:tools}. Theorem~\ref{thm:sqrt} is proved in Sections~\ref{sec:readout} and~\ref{sec:conflict}, without Section~\ref{sec:match}. Sections~\ref{sec:higher} and~\ref{sec:sharp} add what is needed for Theorem~\ref{thm:sharp}(a). Theorem~\ref{thm:tests} is proved in Section~\ref{sec:tests}.

\section{The results}\label{sec:results}

\subsection*{Rules, trees and data}
A \emph{rule} on $q\ge2$ letters is a pair $(\pi,Q)$. Here $\pi$ is a probability vector with $\pi_s>0$ for every letter $s$, and $Q$ is a real $q\times q$ matrix with $Q_{st}>0$ for $s\ne t$, with $\sum_tQ_{st}=0$, and with $\pi_sQ_{st}=\pi_tQ_{ts}$ for all $s,t$. The last condition is called detailed balance and says that the rule is time-reversible. On a branch of length $u\ge0$ the letter $s$ becomes $t$ with probability $P(u)_{st}$, where $P(u)=e^{uQ}$.

A \emph{tree} is an unrooted binary tree with the leaves $0,1,\dots,n-1$, so every other vertex has three neighbors. Edges that end at a leaf are \emph{pendant}, the others are \emph{internal}. Two trees have the same \emph{topology} if there is an isomorphism between them that fixes all leaf labels. Given lengths $x_e\ge0$ of the edges, the letter at one vertex is drawn from $\pi$, and then letters evolve along the edges away from this vertex. By detailed balance all starting vertices give the same law (Lemma~\ref{lem:root}). A \emph{pattern} $\sigma$ gives the letter $\sigma_i$ at each leaf $i$.

Let $0<a\le b$ and $0\le\eta<1$. A \emph{model} on a tree at $(a,b,\eta)$ consists of \emph{nominal lengths} $t_e\in[0,b]$ of all edges, with $t_e\ge a$ on internal edges, and of a random vector $X=(X_e)$ of actual lengths with any joint law such that, almost surely, $|X_e-t_e|\le\eta\,t_e$ for every edge $e$. Its \emph{data} are the probabilities of all patterns, averaged over the law of $X$. The number $\eta$ is \emph{safe for $(a,b)$} if for every $n$ two models at $(a,b,\eta)$ on trees of different topology with $n$ leaves never have the same data. If $\eta$ is safe, then so is every smaller number.

\subsection*{The tests}
For functions $g,h$ of the letter put $\ip gh=\sum_s\pi_sg(s)h(s)$. Let $q=4$, let $f_0=1$ be the constant function, and let $f_0,\dots,f_3$ be eigenvectors of $Q$, $Qf_i=-\lambda_if_i$ with $\lambda_0=0$. For $z=(z_1,z_2,z_3,z_4)\in\{0,1,2,3\}^4$ let
\[
g_z=\ip{f_{z_1}f_{z_2}}{f_{z_3}f_{z_4}},\qquad
A_z=\frac{\ip{f_{z_1}f_{z_2}}{Q(f_{z_3}f_{z_4})}}{g_z}\quad(g_z\ne0),\qquad
\lambda_z=(\lambda_{z_1},\lambda_{z_2},\lambda_{z_3},\lambda_{z_4}) .
\]
Let $\cZ=\{z:g_z\ne0\}$ and $z^*=(z_3,z_2,z_1,z_4)$. As $g_z$ does not change when the entries of $z$ are permuted, $z\in\cZ$ implies $z^*\in\cZ$. The rule \emph{passes the tests} if, for such $\lambda_i$ and $f_i$,
\begin{enumerate}
\item[(1)] $\lambda_0,\lambda_1,\lambda_2,\lambda_3$ are distinct;
\item[(2)] $g_z\ne0$ whenever at least three of the four entries of $z$ are nonzero;
\item[(3)] there is no real polynomial $H$ in four variables of total degree at most $7$ with $A_z-A_{z^*}=H(\lambda_z)$ for all $z\in\cZ$.
\end{enumerate}
By test~1 the $f_i$ are unique up to their order and nonzero factors, and the tests do not depend on these choices. To see where $A_z$ comes from, take four leaves with the split $12|34$, pendant lengths $u_j$ and middle length $s$. The mean of $f_{z_1}(\sigma_1)\cdots f_{z_4}(\sigma_4)$ is $e^{-\sum_j\lambda_{z_j}u_j}\ip{f_{z_1}f_{z_2}}{P(s)(f_{z_3}f_{z_4})}$, and $A_z$ is its logarithmic derivative in $s$ at $s=0$.

\subsection*{Theorems}

\begin{theorem}[Four letters]\label{thm:sharp}
Let $(\pi,Q)$ be a rule on four letters that passes the tests, and let $b>0$.
\begin{enumerate}
\item[(a)] There is a constant $c>0$ with $cb^{1/8}<1$, depending only on the rule and $b$, such that for all $0<a\le b$ every $\eta$ with $0\le\eta\le c\,a^{1/8}$ is safe for $(a,b)$.
\item[(b)] There are constants $C>0$ and $a_0>0$, depending only on the rule and $b$, with the following property. Let $n\ge4$ and $0<a\le a_0$. Then $\eta=Ca^{1/8}$ is less than $1$, and there are three trees with $n$ leaves, the three ways to join the same four groups of leaves by one middle edge, with pairwise different topologies, and models on them at $(a,b,\eta)$ that have the same data. In these models every nominal length, also of a pendant edge, is the mean of the actual length and lies in $[a,b]$, and the middle edge has the constant length~$a$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Every rule]\label{thm:sqrt}
Let $(\pi,Q)$ be a rule on $q\ge2$ letters, and let $b>0$. There is a constant $c>0$ with $c\sqrt b<1$, depending only on the rule and $b$, such that for all $0<a\le b$ every $\eta$ with $0\le\eta\le c\sqrt a$ is safe for $(a,b)$.
\end{theorem}

\begin{theorem}[The tests]\label{thm:tests}
\begin{enumerate}
\item[(a)] Let $\pi=(\frac14,\frac14,\frac14,\frac14)$ and
\[
Q=\begin{pmatrix}-18&3&6&9\\3&-14&5&6\\6&5&-18&7\\9&6&7&-22\end{pmatrix}.
\]
Then $(\pi,Q)$ is a rule and passes the tests.
\item[(b)] Number the letters $0,1,2,3$. Every rule on four letters is determined by the nine numbers $\pi_1,\pi_2,\pi_3$ and $r_{su}=Q_{su}/\pi_u=r_{us}$, $0\le s<u\le3$. The points of\/ $\R^9$ that belong to rules that fail the tests form a set of Lebesgue measure zero.
\end{enumerate}
\end{theorem}

By Theorem~\ref{thm:sharp} the supremum of the safe $\eta$ lies between $c\,a^{1/8}$ and $C a^{1/8}$ for $a\le a_0$. The proof of~(b) uses only tests~1 and~2. It shows that only four branches need to vary, the ones that lead from the middle edge to the four groups, and that at most $256$ different length vectors occur. The interpolation used by Vu-Le~\cite{Vu27} gives~(b) with the exponent $1/12$ in the place of $1/8$ in a few lines (see the end of Section~\ref{sec:match}).

\subsection*{What was known around Theorem~\ref{thm:sqrt}}
If the constant may depend on the number $n$ of species, Theorem~\ref{thm:sqrt} follows in a few lines from classical arguments with tree metrics. Let $f$ be an eigenvector with rate $\lambda>0$, let $D$ be the random length of the path between two leaves, and let $\bar D$ be its mean. The data determine $-\lambda^{-1}\log\E e^{-\lambda D}$. This number is $\bar D+O(\eta^2)$, because $D-\bar D$ has mean zero and is $O(\eta)$. By the four-point condition~\cite{Bun74} the distances between the leaves determine the topology. They still do if they are known only up to an error less than half the shortest internal edge, see~\cite[Section~2]{Mos07} and~\cite{Att99}. This gives the guarantee with $c(n)\sqrt a$. For distances under rate variation see also~\cite{WS97}. One gets more from short quartets. By Erd\H{o}s, Steel, Sz\'ekely and Warnow~\cite{ESSW99} a tree is determined by quartets of leaves, one around each internal edge, in which each leaf is at most about $\log_2n$ edges away from this edge. Their distances are $O(1+\log n)$, and the error becomes $O((1+\log n)^2\eta^2)$. So $\eta\le c\sqrt a/(1+\log n)$ is safe. What Theorem~\ref{thm:sqrt} adds is that the constant does not depend on the number of species.

\subsection*{Models that fail the tests}
For JC and F81 all three nonzero rates are equal, and for K2P two of them are. So these models fail test~1. The eigenvectors of K3P are functions with the values $\pm1$. So $f_1f_1f_2=f_2$ has mean zero, and test~2 fails for $z=(1,1,2,0)$. For TN93 and its special case HKY write the letters in the order A, G, C, T. The vectors
\begin{equation}\label{eq:TN}
u=(1/\pi_A,-1/\pi_G,0,0),\qquad v=(0,0,1/\pi_C,-1/\pi_T)
\end{equation}
are eigenvectors, and $uv=0$. So test~2 fails for every $z$ that begins with their two indices. If two nonzero rates of such a model are equal, then it fails test~1.

If a rule with positive rates on any number of letters has two linearly independent eigenvectors $f,g$ with the same rate $\lambda>0$, then no $\eta<1$ can hide the tree. For four leaves consider the mean of
\[
\bigl(f(\sigma_1)g(\sigma_2)-g(\sigma_1)f(\sigma_2)\bigr)\bigl(f(\sigma_3)g(\sigma_4)-g(\sigma_3)f(\sigma_4)\bigr).
\]
The pendant branches multiply it by $e^{-\lambda(u_1+u_2+u_3+u_4)}$. For the split $12|34$ both factors are then evaluated at two equal letters, so the mean is zero. For $13|24$ with middle length $s>0$ it is $e^{-\lambda(u_1+\dots+u_4)}\sum_{x,y}\pi_xP(s)_{xy}(f(x)g(y)-g(x)f(y))^2>0$, and for $14|23$ it is the negative of this. For $\eta<1$ the internal lengths are positive, so averaging over the lengths does not change these signs, and the splits of all quartets of leaves determine the tree. This is known. The product is the difference of two of the scores of Vu-Le~\cite[Lemma~10]{Vu27}, and for special models it goes back to Lake's invariants~\cite{Lak87}. See~\cite[Theorem~3]{ARS12} for JC and K2P and~\cite{CS17} for F81. For TN93 and HKY the topology can also be identified for every $\eta<1$. With \eqref{eq:TN}, the mean of $u(\sigma_1)u(\sigma_2)v(\sigma_3)v(\sigma_4)$ is positive for the split $12|34$ and zero for the other two. This is known as well, from the draft~\cite{Tn26}. Invariants of this kind are in~\cite{CHT24}.

\subsection*{Limits of the result}
The constants exist and depend on the rule and on $b$. We compute no values, so nothing here is a threshold for real data, and nothing is said about finitely many sites. The rule is known and the same everywhere on the tree, letters start in equilibrium, sites are independent, and there are no insertions or deletions. ``Safe'' is about exact equality of the data of two trees. It does not say how close the data can be or how hard it is to compute the tree. The match in Theorem~\ref{thm:sharp}(b) is for three trees that join the same four groups, and for small $a$. For four-letter rules that fail the tests we prove only the square-root bound, and we do not claim that it is sharp. The sharp order for other numbers of letters is not treated.

\section{Tools}\label{sec:tools}

\subsection*{The rule}
Let $(\pi,Q)$ be a rule on $q$ letters. For a function $g$ of the letter let $|g|=\max_s|g(s)|$. A matrix $N$ acts on such functions by $(Ng)(s)=\sum_tN_{st}g(t)$, and $|N|$ is the corresponding operator norm, the largest absolute row sum. We write $1$ for the constant function, and products of functions are taken pointwise. Let $P(u)=e^{uQ}$ for every real $u$. Then
\begin{equation}\label{eq:P}
P(u)1=1,\qquad P(u+v)=P(u)P(v),\qquad \ip g{P(u)h}=\ip{P(u)g}h .
\end{equation}
The last equation holds because, by detailed balance, $Q$ is self-adjoint for $\ip\cdot\cdot$. With $k=\max_s|Q_{ss}|$ the matrix $Q+k$ has no negative entries and positive entries off the diagonal. So $P(u)=e^{-ku}e^{u(Q+k)}$ has positive entries for $u>0$, and $|P(u)g|\le|g|$ for $u\ge0$. For every $K$ there is a constant $C_K$ with $|P(u)|\le C_K$ and $|P(u)-P(v)|\le C_K|u-v|$ for $|u|,|v|\le K$.

As $Q$ is self-adjoint and $-\ip g{Qg}=\frac12\sum_{s,t}\pi_sQ_{st}(g(s)-g(t))^2$, there is an orthonormal basis $f_0=1,f_1,\dots,f_{q-1}$ with $Qf_i=-\lambda_if_i$, $\lambda_0=0$ and $\lambda_i>0$ for $i>0$. Then $P(u)f_i=e^{-\lambda_iu}f_i$. If a four-letter rule passes the tests, we can use this basis in the tests, because nonzero factors multiply $g_z$ by a nonzero factor and do not change $A_z$.

\subsection*{Rooted trees}
In the proofs we use rooted trees. A \emph{rooted tree} $S$ is a finite binary tree with a root and with distinct labels at the leaves, in which every vertex that is not a leaf has two children. A single leaf is allowed. We identify a vertex with the set of leaves at or below it. So the root is the set of all leaves, and two vertices are disjoint or one contains the other. The family of these sets determines the tree. For a vertex $v$ let $S_v$ be the subtree that consists of $v$ and everything below it. \emph{Lengths} $x$ on $S$ give a number $x_v$ to each vertex $v$ other than the root, the length of the edge above $v$. For vertices $v,w$ let $d_x(v,w)$ be the sum of $x$ over the edges of the path between them.

Let $X\ge0$ be lengths on $S$ and $G$ a function of the pattern on the leaves of $S$. Let $(\M_{S,X}G)(s)$ be the mean of $G$ if the letter at the root is $s$ and letters evolve down the tree. This is a function of $s$. If $S$ is understood, we write $\M_{v,X}$ for $\M_{S_v,X}$. Then
\begin{enumerate}
\item[(M1)] $\M_{S,X}$ is linear, $\M_{S,X}1=1$, and if $S$ is a single leaf $i$ and $G$ is a function of $\sigma_i$, then $\M_{S,X}G=G$;
\item[(M2)] if $v$ and $v'$ are vertices below the two different children of the root, or these children, and $G$, $G'$ depend only on the leaves of $v$ and $v'$, then with the root $\rho$
\[
\M_{S,X}(GG')=P(d_X(\rho,v))\M_{v,X}G\;\cdot\;P(d_X(\rho,v'))\M_{v',X}G' .
\]
With $G'=1$ this gives $\M_{S,X}G=P(d_X(\rho,v))\M_{v,X}G$.
\end{enumerate}

\begin{lemma}[Moving the root]\label{lem:root}
Let letters evolve on a finite tree with lengths $X\ge0$, away from a vertex where the letter has the law $\pi$. The joint law of the letters at all vertices does not depend on the choice of this vertex.
\end{lemma}

\begin{proof}
The probability that the letters are $(s_v)$ is $\pi_{s_w}\prod P(X_e)_{s_es_e'}$, where $w$ is the starting vertex and the edge $e$ leads from the letter $s_e$ to the letter $s_e'$, away from $w$. If $w$ is replaced by a neighbor, only the factor of the edge between them changes its direction, and $\pi_sP(u)_{st}=\pi_tP(u)_{ts}$ by~\eqref{eq:P}.
\end{proof}

Let $v_1,\dots,v_k$ be pairwise disjoint vertices of a rooted tree $S$ with lengths $X\ge0$, let $G_j$ be a function of the pattern on the leaves of $v_j$, and let $\phi_j=\M_{v_j,X}G_j$. Let the root letter have the law $\pi$. For $k=2$ we start at $v_1$ instead and get for the mean
\begin{equation}\label{eq:two}
\ip1{\M_{S,X}(G_1G_2)}=\ip{\phi_1}{P(d_X(v_1,v_2))\phi_2} .
\end{equation}
For $k=4$ the paths between the $v_j$ form a tree with the four leaves $v_j$ and exactly two vertices of degree three. Let $s(X)$ be the length of the \emph{middle path} between these two, and let $u_j(X)$ be the length of the \emph{outer path} from $v_j$ to the nearer one. The tree has the \emph{split} $12|34$ if $v_1,v_2$ are on one side of the middle path. Starting at a vertex of degree three we get, for this split,
\begin{equation}\label{eq:four}
\ip1{\M_{S,X}(G_1G_2G_3G_4)}=\Psi(u(X),s(X);\phi_1,\phi_2,\phi_3,\phi_4),
\end{equation}
\begin{equation}\label{eq:Psi}
\Psi(u,s;\phi_1,\phi_2,\phi_3,\phi_4)=\ip{P(u_1)\phi_1\cdot P(u_2)\phi_2}{P(s)\bigl(P(u_3)\phi_3\cdot P(u_4)\phi_4\bigr)} .
\end{equation}
For the other splits the indices are exchanged accordingly.

\subsection*{From the data to rooted trees}
Let $T$ be a tree with the leaves $0,\dots,n-1$. Put a root on the pendant edge of leaf $0$, at distance $0$ from this leaf. This gives a rooted tree $U$ whose root $\{0,\dots,n-1\}$ has the children $\{0\}$ and $r_0=\{1,\dots,n-1\}$. The edge above $\{0\}$ has length $0$, and the edge above $r_0$ is the pendant edge of leaf $0$. The internal edges of $T$ are the edges above the vertices of $U$ other than the root, $r_0$ and the leaves. Two trees have the same topology if and only if their rooted trees are equal. If models on $T$ and $T'$ with the actual lengths $X$ and $X'$ have the same data, and $U,V$ are the rooted trees, then
\begin{equation}\label{eq:data}
\E\ip1{\M_{U,X}G}=\E\ip1{\M_{V,X'}G}\qquad\text{for every function $G$ of the pattern,}
\end{equation}
because $\ip1{\M_{U,X}G}$ is the mean of $G$ over the patterns for the lengths $X$.

\section{Three trees with the same data}\label{sec:match}

In this section we prove Theorem~\ref{thm:sharp}(b). Let $(\pi,Q)$ be a four-letter rule that passes tests~1 and~2, and let $f_0=1,\dots,f_3$ be the orthonormal basis of Section~\ref{sec:tools}. Constants depend only on the rule and $b$. For $z\in\{0,1,2,3\}^4$ let
\begin{equation}\label{eq:K}
K_z(s)=\ip{f_{z_1}f_{z_2}}{P(s)(f_{z_3}f_{z_4})},\qquad\text{so } K_z(0)=g_z,\quad K_z'(0)=g_zA_z\ (z\in\cZ).
\end{equation}
Since $P(u)\phi=\sum_ie^{-\lambda_iu}\ip{f_i}\phi f_i$, we have
\begin{equation}\label{eq:expand}
\Psi(u,s;\phi_1,\phi_2,\phi_3,\phi_4)=\sum_ze^{-\lambda_z\cdot u}K_z(s)\prod_{j=1}^4\ip{f_{z_j}}{\phi_j} .
\end{equation}
The plan is to choose a random vector $u$ such that the average of $e^{-\lambda_z\cdot u}K_z(a)$ is symmetric in the four entries of $z$. Then the average of $\Psi$ is symmetric in $\phi_1,\dots,\phi_4$, and it does not matter in which way the middle edge joins the four groups.

\begin{lemma}\label{lem:missing}
We have $z\notin\cZ$ if and only if exactly one entry of $z$ is nonzero, or exactly two entries are nonzero and they are different. For such $z$, $K_z(s)=0$ for all $s$.
\end{lemma}

\begin{proof}
If at least three entries are nonzero, then $g_z\ne0$ by test~2. If all entries are $0$, or two are equal and nonzero and the others are $0$, then $g_z=1$. If exactly one entry is $i\ne0$, then $K_z(s)=\ip{f_i}{P(s)1}=0$ or $\ip1{P(s)f_i}=0$. Let exactly two entries be nonzero, with the values $i\ne j$. If they are in the same half of $z$, then $K_z(s)=\ip{f_if_j}{P(s)1}=\ip{f_i}{f_j}=0$ or the mirror image. Otherwise $K_z(s)=\ip{f_i}{P(s)f_j}=e^{-\lambda_js}\ip{f_i}{f_j}=0$.
\end{proof}

For $m\in\{0,1,2,3\}^4$ let $|m|=m_1+\dots+m_4$ and $\lambda_z^m=\prod_j\lambda_{z_j}^{m_j}$, with $0^0=1$. By test~1 the numbers $w_i=\prod_{j\ne i}(\lambda_i-\lambda_j)^{-1}$ are defined, and Lagrange interpolation of the functions $x^e$ gives
\begin{equation}\label{eq:lagrange}
\sum_{i=0}^3w_i\lambda_i^e=0\quad(e=0,1,2),\qquad \sum_{i=0}^3w_i\lambda_i^3=1 .
\end{equation}
Let $W_z=w_{z_1}w_{z_2}w_{z_3}w_{z_4}$. This is symmetric in the entries of $z$ and never $0$. Every array $(p_z)$ of $256$ numbers can be written in exactly one way as $p_z=\sum_mc_m\lambda_z^m$ with $m\in\{0,1,2,3\}^4$, because the $\lambda_i$ are distinct.

\begin{lemma}\label{lem:annihilate}
Let $p_z=\sum_mc_m\lambda_z^m$, and suppose that $\sum_zW_zp_z\lambda_z^m=0$ for all $m\in\{0,1,2,3\}^4$ with $|m|\le8$. Then $c_m=0$ for all $m$ with $|m|>3$.
\end{lemma}

\begin{proof}
Otherwise choose $m^\circ$ with $c_{m^\circ}\ne0$ and $|m^\circ|=D\ge4$ as large as possible. The exponent $(3-m^\circ_j)_j$ has degree $12-D\le8$, so
\[
0=\sum_zW_zp_z\prod_j\lambda_{z_j}^{3-m^\circ_j}=\sum_mc_m\prod_{j=1}^4\Bigl(\sum_{i=0}^3w_i\lambda_i^{m_j+3-m^\circ_j}\Bigr).
\]
By~\eqref{eq:lagrange} the product vanishes if $m_j<m^\circ_j$ for some $j$. The only $m$ with $m_j\ge m_j^\circ$ for all $j$ and $c_m\neq 0$ is $m^\circ$, and its product is $1$. So $c_{m^\circ}=0$, a contradiction.
\end{proof}

A permutation $\tau$ of the positions $1,2,3,4$ acts on tuples by $\tau z=(z_{\tau1},z_{\tau2},z_{\tau3},z_{\tau4})$, and on arrays by $(h\tau)_z=h_{\tau z}$. Let $\cG$ be the group of the $8$ permutations that preserve the split $12|34$. For an array $h$ on $\cZ$ let $Rh=\Avg_{\cG}h-\Avg_{S_4}h$ be the difference of its averages over $\cG$ and over all permutations. With the inner product $\ip h{h'}=\sum_{z\in\cZ}h_zh'_z$ the map $R$ is an orthogonal projection, because $\cG\subset S_4$. Its image $\cV$ consists of the $\cG$-invariant arrays on $\cZ$ whose average over $S_4$ is $0$. If $Rh=0$, then $\Avg_\cG h$ is symmetric under all permutations.

\begin{lemma}\label{lem:span}
The arrays $R\lambda^m=R\bigl((\lambda_z^m)_{z\in\cZ}\bigr)$ with $m\in\{0,1,2,3\}^4$ and $1\le|m|\le8$ span $\cV$.
\end{lemma}

\begin{proof}
Let $\omega\in\cV$ be orthogonal to all of them. Then $\ip\omega{\lambda^m}=\ip{R\omega}{\lambda^m}=\ip\omega{R\lambda^m}=0$ for $|m|\le8$, also for $m=0$, since $R1=0$. Put $p_z=\omega_z/W_z$ for $z\in\cZ$ and $p_z=0$ otherwise. By Lemma~\ref{lem:annihilate}, $p_z=\sum_{|m|\le3}c_m\lambda_z^m$. As $p$ is $\cG$-invariant and the $c_m$ are unique, $c$ is $\cG$-invariant. Let $\tau=(13)$ and $h=p-p\tau$, with the coefficients $c_m'=c_m-c_{\tau m}$. Since $(13)(24)\in\cG$, $p\tau=p\,(24)$. So $c'$ changes its sign if $m_1,m_3$ are exchanged, and also if $m_2,m_4$ are exchanged. It is invariant under $(12)(34)$, which turns $(13)$ into $(24)$. So $c_m'\ne0$ only if $m_1\ne m_3$, $m_2\ne m_4$ and $|m|\le3$. This leaves the values $\{m_1,m_3\}=\{m_2,m_4\}=\{0,1\}$, and $\{0,2\}$ for one pair and $\{0,1\}$ for the other. With $x=\lambda_z$ we get
\[
h_z=(x_1-x_3)(x_2-x_4)\bigl(\alpha+\beta(x_1+x_2+x_3+x_4)\bigr)
\]
with two numbers $\alpha,\beta$. Let $k\ne l$ be nonzero. By Lemma~\ref{lem:missing} neither $z=(0,0,k,l)$ nor $z^*=(k,0,0,l)$ is in $\cZ$. So $0=h_z=\lambda_k\lambda_l(\alpha+\beta(\lambda_k+\lambda_l))$. The pairs $\{1,2\}$ and $\{1,3\}$ give $\beta=0$ and then $\alpha=0$. Hence $p=p\,(13)$. As $(13)$ and $\cG$ generate $S_4$, the arrays $p$ and $\omega$ are symmetric, and $\omega=\Avg_{S_4}\omega=0$.
\end{proof}

Let $Y=\{0,\frac13,\frac23,1\}^4$. For $z\in\cZ$ put $k_z(a)=K_z(a)/g_z$. Then $k_z(a)=1+O(a)$ for $0\le a\le b$, and $k(a)$ is $\cG$-invariant by~\eqref{eq:P}. For $0<\rho\le1$ and $y\in Y$ let $h_y$ be the array $h_y(z)=k_z(a)\,e^{-\rho\,\lambda_z\cdot y}$ on $\cZ$.

\begin{lemma}\label{lem:weights}
There are constants $M\ge1$ and $a_1>0$ such that, for $0<a\le a_1$ and $\rho=Ma^{1/8}$, we have $\rho\le1$ and there are $p_y\ge0$, $y\in Y$, with $\sum_yp_y=1$ and $\sum_yp_yRh_y=0$.
\end{lemma}

\begin{proof}
Suppose that there are no such $p_y$ for some $a$ and $\rho\le1$. Then $0$ is not in the convex hull of the points $Rh_y$ of $\cV$. Let $\omega$ be the point of this hull that is closest to $0$, divided by its norm. Then $\omega\in\cV$ is a unit vector and $\ip\omega{h_y}=\ip\omega{Rh_y}>0$ for all $y$. Consider the mean of these $256$ numbers. The mean of the arrays $h_y$ is $k_z(a)E_z$ with $E_z=\frac1{256}\sum_ye^{-\rho\,\lambda_z\cdot y}\in(0,1]$. As $Y$ is symmetric in the four coordinates, $E$ is symmetric, so $\ip\omega E=\ip\omega{RE}=0$. Hence the mean is $\ip\omega{(k(a)-1)E}\le C_1a$ with a constant $C_1$. All numbers are positive, so
\begin{equation}\label{eq:squeeze}
0<\ip\omega{h_y}\le256\,C_1a\qquad\text{for every }y\in Y .
\end{equation}
For $e=0,1,2,3$ let $\nu^{(e)}$ be the real weights on the four points of $\{0,\frac13,\frac23,1\}$ with $\sum_\xi\nu^{(e)}_\xi\,\xi^k=1$ for $k=e$ and $0$ for the other $k\le3$. Taylor's formula gives $\sum_\xi\nu^{(e)}_\xi e^{-\rho x\xi}=\rho^e\bigl((-x)^e/e!+O(\rho)\bigr)$ for $x\in\{\lambda_0,\dots,\lambda_3\}$. For $m\in\{0,1,2,3\}^4$ with $1\le|m|\le8$ we sum with the weights $\prod_j\nu^{(m_j)}_{y_j}$ and get
\[
\sum_{y\in Y}\Bigl(\prod_j\nu^{(m_j)}_{y_j}\Bigr)h_y(z)=\rho^{|m|}\Bigl(\prod_j\frac{(-1)^{m_j}}{m_j!}\;\lambda_z^m+O(\rho+a)\Bigr).
\]
By~\eqref{eq:squeeze} the inner product of the left side with $\omega$ is $O(a)$. Hence, with a constant $C_2$,
\[
|\ip\omega{\lambda^m}|\le C_2(a\rho^{-8}+\rho+a)\qquad(1\le|m|\le8).
\]
By Lemma~\ref{lem:span} the largest of the numbers $|\ip\omega{\lambda^m}|=|\ip\omega{R\lambda^m}|$ is positive for every unit vector $\omega\in\cV$. By compactness it is at least a constant $c_0>0$. With $\rho=Ma^{1/8}$ we have $a\rho^{-8}=M^{-8}$. So if $M\ge1$ is chosen with $C_2M^{-8}\le c_0/3$, this is a contradiction for all small enough $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}(b)]
Take $M,a_1$ and $p$ from Lemma~\ref{lem:weights}, and let $\bar p$ be the average of $p$ over the action of $\cG$ on $Y$. For $y\in Y$ let $u_y=(\frac b2+\rho y_j)_{j=1,\dots,4}$. Put
\[
\bar K_z=\sum_{y\in Y}\bar p_y\,e^{-\lambda_z\cdot u_y}K_z(a) .
\]
For $z\notin\cZ$ this is $0$ by Lemma~\ref{lem:missing}. For $z\in\cZ$ it is $g_ze^{-\frac b2(\lambda_{z_1}+\dots+\lambda_{z_4})}$ times $\sum_y\bar p_yh_y(z)$. The last array is the average over $\cG$ of $\sum_yp_yh_y$, since $k(a)$ is $\cG$-invariant, and it is symmetric because $R\sum_yp_yh_y=0$. So $\bar K_z$ is symmetric in the entries of $z$. By~\eqref{eq:expand}
\[
\Phi(\phi_1,\phi_2,\phi_3,\phi_4)=\sum_{y\in Y}\bar p_y\,\Psi(u_y,a;\phi_1,\phi_2,\phi_3,\phi_4)=\sum_z\bar K_z\prod_{j=1}^4\ip{f_{z_j}}{\phi_j}
\]
does not change if the functions $\phi_1,\dots,\phi_4$ are permuted.

\emph{The trees.} Divide the leaves into the groups $\{1,4,5,\dots,n-1\}$, $\{2\}$, $\{3\}$, $\{0\}$, and choose a rooted tree on each. Take an edge, the middle edge, and join each of its ends to the roots of two groups. This gives three trees, one for each way to form two pairs of groups. Each of them has an edge that separates the leaves of one pair from those of the other, and the other two trees have no such edge. So the topologies are pairwise different. With probability $\bar p_y$ let the middle edge have length $a$, let the four edges from it to the groups have the lengths $u_{y,1},\dots,u_{y,4}$, and let all other edges have length $b$. The length $u_{y,j}$ belongs to the $j$-th of four positions at the middle edge, where the positions $1,2$ are at one end and $3,4$ at the other. In the three trees these positions are taken by the groups $1,2,3,4$, by the groups $1,3,2,4$ and by the groups $1,4,2,3$, in this order. So in the second tree, for example, group $3$ has the length $u_{y,2}$ and group $2$ has the length $u_{y,3}$. For a pattern $\sigma$ let $\phi_j(s)$ be the probability that the leaves of group $j$ show the letters of $\sigma$ if the root of the group has the letter $s$. By~\eqref{eq:four} the probability of $\sigma$ is $\Phi(\phi_1,\phi_2,\phi_3,\phi_4)$ for the tree that pairs $12|34$, and $\Phi(\phi_1,\phi_3,\phi_2,\phi_4)$ and $\Phi(\phi_1,\phi_4,\phi_2,\phi_3)$ for the other two. These numbers are equal.

\emph{The bounds.} Let the nominal lengths be the means. For the four varying edges they lie in $[\frac b2,\frac b2+\rho]$, and the deviation is at most $\rho\le\frac{2\rho}b\cdot\frac b2$. So the model has the relative variation $\eta=2\rho/b=Ca^{1/8}$ with $C=2M/b$. Choose $a_0\le\min(a_1,b/2)$ with $Ma_0^{1/8}<b/2$. Then $\eta<1$, all nominal lengths lie in $[a,b]$, and the middle edge has the constant length $a$.
\end{proof}

\subsection*{A weaker exponent by interpolation}
The $256$ arrays $(e^{-\rho\,\lambda_z\cdot y})_z$, $y\in Y$, form a square matrix. It is a tensor product of four $4\times4$ matrices, and its inverse has norm $O(\rho^{-12})$, where $12$ is the largest value of $|m|$. So for each split one can solve for weights on $Y$ that replace the factor $k_z(a)=1+O(a)$ by $1$. They differ from the uniform weights by $O(a\rho^{-12})$ and are positive for $\rho=Ma^{1/12}$ with a large $M$. This is the kind of interpolation that Vu-Le~\cite{Vu27} uses, and it gives Theorem~\ref{thm:sharp}(b) with the exponent $1/12$. By Lemma~\ref{lem:span} only the exponents $m$ with $|m|\le8$ matter, which gives $1/8$. That a match for four leaves extends to groups of leaves is the fusion of Allman, Rhodes and Sullivant~\cite{ARS12}.

\section{Measuring the letter at the top of a subtree}\label{sec:readout}

The letter at an inner vertex cannot be seen. In this section we construct, from the letters at the leaves below it, a quantity whose mean is right up to an error of order $\eps$, where $\eps$ measures the variation of the lengths. The important point is that the constant does not depend on the number of leaves. This section works for every rule. If the lengths are known exactly, unbiased linear estimates of an eigenvector at the root are classical, see~\cite[Lemma~5.3]{MP03}. Recursive estimates with inexact lengths and their bias are studied in~\cite{MRS13}, and the sensitivity of likelihood-based estimates in~\cite{CLRS25}.

Fix $B>0$. \emph{Reference lengths} $m$ on a rooted tree $S$ are lengths with values in $[0,B]$. Lengths $X\ge0$ on $S$ are \emph{$(L,\eps)$-close} to $m$ if $|d_X(v,w)-d_m(v,w)|\le\eps$ for all vertices $w\subset v$ of $S$ with $d_m(v,w)\le L$. This passes to subtrees and to smaller $L$. A \emph{readout} for $S$ is a linear map $R$ from functions of the letter to functions of the pattern on the leaves of $S$ with $R(1)=1$. Its \emph{matrix} at $X$ is $N_X=\M_{S,X}R$. So $(N_Xc)(s)$ is the mean of $R(c)$ if the letter at the root is $s$, and $N_X1=1$. If $N_X$ is the identity $I$, then $R(c)$ is an unbiased estimate of $c$ at the root. In this section constants depend only on the rule and $B$.

\begin{lemma}\label{lem:readout}
There are constants $L_1,K_1,\eps_1>0$ such that for every rooted tree $S$ with reference lengths $m$ and every $0<\eps\le\eps_1$ there is a readout $R$ for $S$ with $|N_X-I|\le K_1\eps$ for all $X$ that are $(L_1,\eps)$-close to $m$.
\end{lemma}

The rest of this section is the proof. We let $L_1=6B$ and $\eps\le1$, and consider only $X$ that are $(6B,\eps)$-close to $m$.

\subsection*{The chain}
At each vertex that is not a leaf call one child the first and the other one the second. Let $v_0$ be the root of $S$. If $v_j$ is defined and not a leaf, walk from $v_j$ always to the first child until the distance $d_m$ from $v_j$ is at least $B$, and call this vertex $v_{j+1}$, if it exists. As edges are at most $B$ long, $\gamma_j=d_m(v_j,v_{j+1})\in[B,2B]$. So for every $J\ge0$ either $v_0,\dots,v_J$ exist and are not leaves, or there is a leaf at distance $d_m\le2BJ$ from the root.

\emph{Leaf case.} If a leaf $i$ has distance $d=d_m(v_0,\{i\})\le6B$ from the root, let $R(c)(\sigma)=(P(-d)c)(\sigma_i)$. By (M2) $N_X=P(d_X(v_0,\{i\})-d)$, and so $|N_X-I|=O(\eps)$.

\emph{Steps.} Let $v_j$ be a vertex of the chain that is not a leaf, $w_j$ its second child, and $R_j$ a readout for $S_{w_j}$ with the matrix $M_j$ at $X$. Put
\[
N_j=P(X_{w_j})M_jP(-m_{w_j}) .
\]
This is the matrix, seen from $v_j$, of the readout $c\mapsto R_j(P(-m_{w_j})c)$. So $N_j1=1$ and
\begin{equation}\label{eq:Nj}
N_j-I=P(X_{w_j})(M_j-I)P(-m_{w_j})+P(X_{w_j}-m_{w_j})-I=O(|M_j-I|+\eps) .
\end{equation}
A family $(\phi_X)$ of functions of the letter, indexed by the close lengths $X$, is \emph{available} at a vertex $v$ if there is a function $G$ of the pattern on the leaves of $v$ that does not depend on $X$ and satisfies $\phi_X=\M_{v,X}G$ for all $X$. Available families at $v$ form a linear space that contains $1$. For a function $c$ of the letter and an available family $\phi$ at $v_{j+1}$ let
\begin{equation}\label{eq:T}
\T_j(c)\phi=N_jc\cdot P(d_X(v_j,v_{j+1}))\phi .
\end{equation}
By (M2) this family is available at $v_j$: if $\phi$ comes from $G$, it comes from $R_j(P(-m_{w_j})c)\,G$. Note that $\T_j(1)\phi=P(d_X(v_j,v_{j+1}))\phi$ and $\T_j(c)1=N_jc$. We use the last expression also if $v_{j+1}$ does not exist.

\subsection*{The weights}
Let $P_0=P(\gamma_0)$, $P_1=P(\gamma_1)$ and $P_{01}=P_0P_1=P(\gamma_0+\gamma_1)$. All entries are positive. For letters $s,\alpha$ let $\E^s_\alpha$ be the mean over the letter $u$ with the probabilities $P_0(s,u)P_1(u,\alpha)/P_{01}(s,\alpha)$. Let $\alpha\ne \beta$ and $\psi(u)=P_1(u,\beta)/P_1(u,\alpha)$. This function is not constant, because the columns $\alpha$ and $\beta$ of the invertible matrix $P_1$ are not proportional. We have $\E^s_\beta[g]=\E^s_\alpha[g\psi]/\E^s_\alpha[\psi]$ for every function $g$, so
\[
\E^s_\beta[\psi]-\E^s_\alpha[\psi]=\bigl(\E^s_\alpha[\psi^2]-\E^s_\alpha[\psi]^2\bigr)/\E^s_\alpha[\psi]>0 .
\]
Hence we can define $\chi_{\alpha\beta}(u,s)=(\psi(u)-\E^s_\alpha[\psi])/(\E^s_\beta[\psi]-\E^s_\alpha[\psi])$, and then
\[
\E^s_\alpha[\chi_{\alpha\beta}(\cdot,s)]=0,\qquad \E^s_\beta[\chi_{\alpha\beta}(\cdot,s)]=1 .
\]
These functions depend continuously on $(\gamma_0,\gamma_1)\in[B,2B]^2$, so they are bounded by a constant. For a function $c$ of the letter let $\hat c=P_{01}^{-1}c$ and
\[
W_c(\alpha,\beta,u,s)=\hat c(\alpha)+(\hat c(\beta)-\hat c(\alpha))\chi_{\alpha\beta}(u,s),\qquad W_c(\alpha,\alpha,u,s)=\hat c(\alpha) .
\]
This is linear in $c$, it is $O(|c|)$, $W_1=1$, and for all $s,\alpha,\beta$
\begin{equation}\label{eq:W}
\begin{split}
\sum_uP_0(s,u)P_1(u,\alpha)W_c(\alpha,\beta,u,s)&=P_{01}(s,\alpha)\hat c(\alpha),\\
\sum_uP_0(s,u)P_1(u,\beta)W_c(\alpha,\beta,u,s)&=P_{01}(s,\beta)\hat c(\beta) .
\end{split}
\end{equation}

\subsection*{The combined readout}
Let $v_0,\dots,v_3$ exist and not be leaves, and let the readouts $R_0,\dots,R_3$ at $w_0,\dots,w_3$ have errors $|M_j-I|\le\zeta\le1$. Let $1_\alpha$ be the indicator function of the letter $\alpha$. Define
\[
\mathrm{out}=\sum_{\alpha,\beta,y,y'}W_c(\alpha,\beta,y,y')\;\T_0(1_{y'})\,\T_1(1_y)\,\T_2(1_\beta)\,\T_3(P(-\gamma_2)1_\alpha)1 .
\]
In words, the letter at $v_2$ is read twice, from the leaves below $w_3$ with the result $\alpha$ and from those below $w_2$ with the result $\beta$, and the letters at $v_1$ and $v_0$ are read once. The family $\mathrm{out}$ is available at $v_0$, the underlying function of the pattern is linear in $c$, and for $c=1$ it is $1$, because $W_1=1$ and $R_j(1)=1$. So we have a readout $R$ for $S$ with $N_Xc=\mathrm{out}$. We claim
\begin{equation}\label{eq:out}
|N_X-I|\le K(\eps+\zeta^2)
\end{equation}
with a constant $K$. Let $P_0',P_1',P_2'$ be the matrices $P(d_X(v_j,v_{j+1}))$ for $j=0,1,2$, and let $N_3'=P_2'N_3P(-\gamma_2)$. By~\eqref{eq:T}
\[
\mathrm{out}(s)=\sum N_0(s,y')P_0'(s,u)N_1(u,y)P_1'(u,x)N_3'(x,\alpha)N_2(x,\beta)W_c(\alpha,\beta,y,y'),
\]
where the sum is over $y',u,y,x,\alpha,\beta$. By~\eqref{eq:Nj}, and in the same way for $N_3'$, the matrices $E=N_3'-I$, $E'=N_2-I$, $N_0-I$, $N_1-I$ are $O(\eps+\zeta)$, and their rows sum to $0$. If we replace $P_0',P_1'$ by $P_0,P_1$, the error is $O(\eps|c|)$. Then we expand $N_3'(x,\alpha)N_2(x,\beta)$ into four terms.

(i) For $\alpha=\beta=x$ the weight is $\hat c(x)$. As the rows of $N_0,N_1$ sum to $1$, the term is $\sum_xP_{01}(s,x)\hat c(x)=c(s)$.

(ii) For $E(x,\alpha)$ and $\beta=x$ we replace $N_0,N_1$ by $I$, with an error $O((\eps+\zeta)^2|c|)$. Then $y=u$, $y'=s$, and by~\eqref{eq:W} the sum over $u$ is $P_{01}(s,x)\hat c(x)$. This does not depend on $\alpha$. As $\sum_\alpha E(x,\alpha)=0$, the term vanishes.

(iii) For $\alpha=x$ and $E'(x,\beta)$ the same argument works with the other half of~\eqref{eq:W}.

(iv) The term with $E(x,\alpha)E'(x,\beta)$ is $O((\eps+\zeta)^2|c|)$.

Since $(\eps+\zeta)^2\le2\eps+2\zeta^2$ for $\eps\le1$, this proves~\eqref{eq:out}.

\subsection*{Induction}
Increase $K$ such that $K\ge1$ and the error in the leaf case is at most $K\eps$. Let $4K^2\eps_1\le1$. We show by induction on the number of leaves of $S$ that there is a readout with error at most $2K\eps$. If there is no leaf within distance $6B$ of the root, then $v_0,\dots,v_3$ exist and are not leaves. By induction there are readouts for the smaller trees $S_{w_j}$ with errors at most $\zeta=2K\eps\le1$. By~\eqref{eq:out} the combined readout has an error of at most $K(\eps+4K^2\eps^2)\le2K\eps$. This proves Lemma~\ref{lem:readout} with $K_1=2K$.\qed

\section{From large trees to four close groups}\label{sec:conflict}

In this section we compare two large trees with the same data. We find four common subtrees that are close together and that the two trees join in different ways. At the end this proves Theorem~\ref{thm:sqrt}. The results are used again for Theorem~\ref{thm:sharp}(a).

\subsection*{Setting}
Let $T,T'$ be trees of different topology with the same leaves, with models at $(a,b,\eta)$ that have the same data. Since a model at $(a,b,0)$ is also one at $(a,b,\eta)$ for every $\eta$, we may assume $\eta>0$. We also assume $\eta\le\eta_0\le\frac18$ and make $\eta_0$ smaller when needed. All conditions on $\eta_0$ involve only constants that depend on the rule and $b$. Let $U,V$ be the rooted trees, $X,X'$ the actual lengths and $m,m'$ their means. Let $B=2b$. Then $0\le m\le(1+\eta)b\le B$, and $m_v\ge(1-\eta)a\ge a/2$ on internal edges. If $t$ is the nominal length of an edge, then $t\le2m_v$ and $|X_v-m_v|\le2\eta t\le4\eta m_v$ almost surely. So almost surely
\begin{equation}\label{eq:rel}
|d_X(v,w)-d_m(v,w)|\le4\eta\,d_m(v,w)\qquad\text{for all vertices $v,w$ of $U$,}
\end{equation}
and the same holds for $m'$, $X'$ and $V$.

We fix a class of readouts for lengths in $[0,B]$ with constants $L,K,\eps_0$: for every rooted tree with reference lengths and every $0<\eps\le\eps_0$ a readout with $|N_X-I|\le K\eps$ for all $(L,\eps)$-close $X$. For Theorem~\ref{thm:sqrt} this is the class of Lemma~\ref{lem:readout}. For Theorem~\ref{thm:sharp}(a) it will be the one of Lemma~\ref{lem:higher}. We put
\[
\eps=(4L+5)\eta
\]
and let $\eta_0$ be so small that $\eps\le\eps_0$. From now on constants depend only on the rule, $b$ and this class, and $O(\cdot)$ refers to such constants.

\emph{Common and calibrated vertices.} A set $c$ of leaves is a \emph{common vertex} if it is a vertex of $U$ and of $V$ and $U_c=V_c$. All vertices below a common vertex are common, and leaves are common. The roots and the vertex $r_0=\{1,\dots,n-1\}$ are not common, since otherwise $U=V$. A common vertex $c$ is \emph{calibrated} if
\[
|d_m(v,w)-d_{m'}(v,w)|\le\eta\quad\text{for all vertices $w\subset v\subseteq c$ of $U_c$ with $d_m(v,w)\le L$.}
\]
Leaves are calibrated. For a calibrated $c$ fix the readout $R_c$ for the tree $U_c=V_c$ with the reference lengths $m$ and the number $\eps$. For a leaf $i$ let $R_c(g)=g(\sigma_i)$. Almost surely $X$ and $X'$ are both $(L,\eps)$-close to $m$ on $U_c$, because by~\eqref{eq:rel} the errors are at most $4\eta L$ and $4\eta(L+\eta)+\eta\le(4L+5)\eta$. So one and the same function $R_c(g)$ of the pattern serves both trees. Its random matrices $N_c$ in $U$ at $X$ and $N_c'$ in $V$ at $X'$ satisfy $|N_c-I|,|N_c'-I|\le K\eps$.

\begin{lemma}[Pairs]\label{lem:pair}
Every calibrated vertex $c$ has a number $\Theta_c=O(\eta)$, which is $0$ if $c$ is a leaf, such that the following holds. For every $D_0$ there is a constant $C_5=C_5(D_0)$ such that, if $\eta_0$ is small enough depending on $D_0$, any two disjoint calibrated vertices $c,e$ with $d_m(c,e)\le D_0$ or $d_{m'}(c,e)\le D_0$ satisfy
\[
|d_m(c,e)-d_{m'}(c,e)-\Theta_c-\Theta_e|\le C_5\eta^2 .
\]
\end{lemma}

\begin{proof}
Let $f$ be an eigenvector with $\ip ff=1$ and rate $\lambda>0$. Write $N_cf=(1+\mu_c)f+\rho_c$ with $\ip{\rho_c}f=0$. Then $\mu_c$ and $|\rho_c|$ are $O(\eta)$. Use~\eqref{eq:data} for $G=R_c(f)R_e(f)$. By~\eqref{eq:two} the left side is
\[
\cE=\E\ip{N_cf}{P(D_X)N_ef}=\E\bigl[(1+\mu_c)(1+\mu_e)e^{-\lambda D_X}\bigr]+O(\eta^2),\qquad D_X=d_X(c,e),
\]
because $P(D_X)f=e^{-\lambda D_X}f$ and $\ip{\rho_c}f=\ip{\rho_e}f=0$. The right side is the same expression $\cE'$ for $V$, with $\mu'_c$, $\mu'_e$ and $D'_{X'}=d_{X'}(c,e)$. Let $D=d_m(c,e)$ and $D'=d_{m'}(c,e)$.

Suppose $D\le D_0$. The other case is symmetric. By~\eqref{eq:rel} $D_X\le2D_0$, so $\cE\ge\frac14e^{-2\lambda D_0}$ for small $\eta_0$. On the other hand $D'_{X'}\ge D'/2$, so $\cE'\le2e^{-\lambda D'/2}+O(\eta^2)$. As $\cE=\cE'$, $D'$ is bounded by a constant $D_1\ge D_0$. So $|D_X-D|$ and $|D'_{X'}-D'|$ are $O(\eta)$, and their signed means are $0$. Hence
\[
e^{\lambda D}\cE=\E\bigl[(1+\mu_c)(1+\mu_e)e^{-\lambda(D_X-D)}\bigr]+O(\eta^2)=1+\E\mu_c+\E\mu_e+O(\eta^2),
\]
and $-\lambda^{-1}\log\cE=D-(\E\mu_c+\E\mu_e)/\lambda+O(\eta^2)$. The same holds for $V$. As $\cE=\cE'$, the claim follows with $\Theta_c=(\E\mu_c-\E\mu_c')/\lambda$. This number depends only on $c$, and for a leaf $N_c=N_c'=I$.
\end{proof}

The numbers $\Theta_c$ act like a small change of the length of the edge above $c$. Estimates of distances between hidden vertices with such a bias at each endpoint also occur in~\cite[Proposition~7]{MRS13}. In the next lemma and later the numbers cancel, because every vertex occurs equally often with each sign.

\begin{lemma}[Calibration]\label{lem:calib}
If $\eta_0$ is small enough and $c$ is a common vertex that is not a leaf, then both children of $c$ are calibrated.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:pair} with $D_0=L+5B$, and let $2C_5\eta_0\le1$. We use induction on the number of leaves of $c$. Let $v,v'$ be the children of $c$. We show that $v$ is calibrated. Let $w\subset v_1\subseteq v$ be vertices with $d_m(v_1,w)\le L$. If $v_1\ne v$, then $v$ is not a leaf, and $v_1$ is at or below a child of $v$. This child is calibrated by induction, so the claim holds for $v_1$ and $w$. Let $v_1=v$ and $\ell=d_m(v,w)$. Let $x$ be the child of $v$ that does not contain $w$. It is calibrated by induction. Let $A$ be $v'$ if $v'$ is a leaf, and a child of $v'$ otherwise. It is calibrated, in the second case by induction. If $w$ is a leaf, then in both trees
\[
2\,d(v,w)=d(A,w)+d(x,w)-d(A,x) .
\]
If $w$ is not a leaf, its children $w_1,w_2$ are calibrated by induction, and in both trees
\[
2\,d(v,w)=d(A,w_1)+d(x,w_2)-d(A,x)-d(w_1,w_2) .
\]
In $U$ all these distances are at most $L+5B$. By Lemma~\ref{lem:pair} each changes between the trees by its two numbers $\Theta$, up to $C_5\eta^2$. The numbers $\Theta$ cancel, where in the first case $\Theta_w=0$. So $2|\ell-d_{m'}(v,w)|\le4C_5\eta^2$, and hence $|\ell-d_{m'}(v,w)|\le2C_5\eta^2\le\eta$.
\end{proof}

\emph{Representatives.} For a common vertex $c$ let $\hat c=c$ if $c$ is a leaf, and otherwise let $\hat c$ be one of its children, the same one in both trees. By Lemma~\ref{lem:calib} $\hat c$ is calibrated. Moving from $c$ to $\hat c$ adds at most $B$ to the distance from any vertex disjoint from $c$. For four pairwise disjoint common vertices $c_1,\dots,c_4$ the \emph{contrast}
\begin{equation}\label{eq:contrast}
\kappa=d(c_1,c_3)+d(c_2,c_4)-d(c_1,c_2)-d(c_3,c_4)
\end{equation}
does not change if the $c_j$ are replaced by the $\hat c_j$. By Lemma~\ref{lem:pair} with $D_0=L+5B$, applied to representatives, for small $\eta_0$
\begin{equation}\label{eq:near}
\text{$d(c,e)\le2B$ in one tree implies $d(c,e)\le5B$ in the other}
\end{equation}
for disjoint common vertices $c,e$. Indeed the distance of the representatives is at most $4B$ in one tree and at most $5B$ in the other.

\begin{lemma}[Conflict]\label{lem:conflict}
For small $\eta_0$ there are four pairwise disjoint common vertices whose contrast~\eqref{eq:contrast} is at least $a$ in one of the trees $U,V$, with the lengths $m$ or $m'$, and at most $0$ in the other, and whose mutual distances are at most $17B$ in one of the trees.
\end{lemma}

\begin{proof}
\emph{Counting.} Let $\Ch(U)$ be the set of vertices of $U$ that are not common and whose two children are common. Let $\Mo(U)$ be the set of vertices that are not common and have two children that are not common. If $v$ is not common, then among the vertices at and below $v$ there is one more in $\Ch(U)$ than in $\Mo(U)$. This follows by induction. If both children of $v$ are common, the numbers are $1$ and $0$. If one is common, both numbers come from the other child. If none is common, the numbers for the children are added, and $v$ itself is in $\Mo(U)$. So $\#\Ch(U)=\#\Mo(U)+1$, and the same holds for $V$. We may assume $\#\Ch(U)\ge\#\Ch(V)$. Suppose that the lemma is false. We construct an injective map from $\Ch(U)$ to $\Mo(V)$. This gives $\#\Ch(U)\le\#\Ch(V)-1$, a contradiction.

\emph{Facts.} Let $c\in\Ch(U)$, and let $c_0,c_1$ be its children. In $U$ their distance is at most $2B$, so $d_{m'}(c_0,c_1)\le5B$ by~\eqref{eq:near}. Let $x$ be the smallest vertex of $V$ that contains $c_0$ and $c_1$.
\begin{enumerate}
\item[(F1)] $c_0$ and $c_1$ are not the two children of $x$ in $V$. Otherwise $x=c_0\cup c_1=c$ and $V_c=U_c$, and $c$ is common.
\item[(F2)] $x$ and the vertices above $x$ are not common. If $x$ is common, then it is a vertex of $U$ that contains $c_0$ and $c_1$. So it contains $c$, and then $c$ is common.
\item[(F3)] $c$ is not the root of $U$, since $r_0$ is not common. So $0\notin c$, and $x\subseteq r_0$ is not the root of~$V$.
\end{enumerate}
By (F1) one of $c_0,c_1$ is not a child of $x$. Call it $\alpha$ and the other one $\beta$. Let $w$ be the child of $x$ that contains $\alpha$, and let $o$ be the child of $w$ that does not contain $\alpha$. We say that \emph{inside is near} if there is a common vertex $e\subseteq o$ with $d_{m'}(w,e)\le8B$, and that \emph{outside is near} if there is a common vertex $e$ of $V$, disjoint from $x$, with $d_{m'}(x,e)\le8B$.

\emph{Not both are near.} Otherwise let $e_1\subseteq o$ and $e_2$ be such vertices. Then $\alpha,\beta,e_1,e_2$ are pairwise disjoint. In $V$ the path from $\alpha$ to $\beta$ runs through $w$ and $x$ and has length at most $5B$, so all mutual distances are at most $17B$. For $(c_1,c_2,c_3,c_4)=(\alpha,\beta,e_1,e_2)$ in~\eqref{eq:contrast} we have in $V$
\begin{gather*}
d(\alpha,e_1)\le d(\alpha,w)+d(w,e_1),\qquad d(\beta,e_2)\le d(\beta,x)+d(x,e_2),\\
d(\alpha,\beta)=d(\alpha,w)+d(w,x)+d(x,\beta),\qquad d(e_1,e_2)=d(e_1,w)+d(w,x)+d(x,e_2),
\end{gather*}
so $\kappa\le-2d(w,x)\le0$. In $U$ the disjoint vertices $e_1,e_2$ are both disjoint from $c=\alpha\cup\beta$. As only the leaf $0$ is outside of $r_0$, this shows $c\ne r_0$. So the edge above $c$ is an internal edge. With the parent $c^-$ of $c$ we get in the tree $U$
\[
\kappa=d(c,e_1)+d(c,e_2)-d(e_1,e_2)=2m_c+d(c^-,e_1)+d(c^-,e_2)-d(e_1,e_2)\ge2m_c\ge a .
\]
So the lemma is true, against our assumption.

\emph{The map.} If inside is not near, map $c$ to $o$ and say that $c$ goes \emph{in}. Then $o$ is not common, since $d(w,o)\le B$, so it is not a leaf. Its children have distance at most $2B$ from $w$, so they are not common either, and $o\in\Mo(V)$. If inside is near, then outside is not near. In this case map $c$ to the parent $x^-$ of $x$, which exists by (F3), and say that $c$ goes \emph{out}. By (F2) $x$ and $x^-$ are not common. The other child of $x^-$ has distance at most $2B$ from $x$, so it is not common. Hence $x^-\in\Mo(V)$.

\emph{The map is injective.} Let $c\ne d$ in $\Ch(U)$ have the same image $\nu$, and let $x_d,w_d,o_d,\alpha_d$ be the vertices $x,w,o,\alpha$ of $d$. Note that $c$ and $d$ are disjoint, because the vertices below an element of $\Ch(U)$ are common.

\emph{Case 1: both go in, or both go out and $x=x_d$.} If both go in, then $o=o_d=\nu$, and $w=w_d$ is the parent of $\nu$. Put $y=w$ in this case and $y=x$ in the other. In $V$ the vertex $y$ lies on the path between the children $c_0,c_1$ of $c$ and on the path between the children $d_0,d_1$ of $d$. Take $(c_0,c_1,d_0,d_1)$ in~\eqref{eq:contrast}. In $V$ the mutual distances are at most $10B$, and $\kappa\le0$ by the triangle inequality through $y$. In $U$ we have $\kappa=2d(c,d)$. Since $c$ and $d$ are disjoint and do not contain $0$, neither is $r_0$ or the root. So the path between them contains the two internal edges above $c$ and $d$, and $\kappa\ge2(\frac a2+\frac a2)\ge a$. So the lemma is true, against our assumption.

\emph{Case 2: both go out and $x\ne x_d$.} Then $x$ and $x_d$ are the two children of $\nu$. The vertex $\alpha_d\subset x_d$ is common and disjoint from $x$, and $d(x,\alpha_d)\le2B+5B$. So outside is near for $c$, a contradiction.

\emph{Case 3: one goes in and the other one out.} Let $c$ go in and $d$ go out. Then $\nu=o$ is the parent of $x_d$. The common vertex $\alpha_d\subset x_d$ lies below $o$, and $d(w,\alpha_d)\le B+B+5B$. So inside is near for $c$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sqrt}]
Use the readouts of Lemma~\ref{lem:readout}. Suppose that two models on trees of different topology at $(a,b,\eta)$ have the same data and $\eta\le\eta_0$, with $\eta_0$ so small that all lemmas apply. Take the four vertices of Lemma~\ref{lem:conflict} and their representatives. The distances of the representatives are at most $19B$ in one tree, so Lemma~\ref{lem:pair} with $D_0=19B$ applies to all pairs. In the contrast every vertex occurs once with each sign, so the numbers $\Theta$ cancel. The contrasts in the two trees therefore differ by at most $4C_5\eta^2$, and Lemma~\ref{lem:conflict} gives $a\le4C_5\eta^2$.

Let $c=\min\bigl(\eta_0/\sqrt b,\,(8C_5)^{-1/2}\bigr)$. If $0<a\le b$ and $0\le\eta\le c\sqrt a$, then $\eta\le\eta_0$ and $4C_5\eta^2\le a/2$. So the data cannot be the same.
\end{proof}

\section{Measurements of higher order}\label{sec:higher}

From now on $q=4$ and the rule passes tests~1 and~2. The readouts of Section~\ref{sec:readout} have an error of order $\eps$. In this section we improve them to any order $\eps^r$, except for an error on the diagonal that looks like a change of the length of a pendant edge. For Theorem~\ref{thm:sharp}(a) we need $r=8$.

We use the orthonormal basis $f_0=1,f_1,f_2,f_3$ and write $N_{ji}=\ip{f_j}{Nf_i}$ for the entries of a matrix. Let $C_{ijk}=\ip{f_if_j}{f_k}$. By test~2, $C_{ijk}\ne0$ for $i,j,k>0$. We write $[i=j]$ for $1$ if $i=j$ and $0$ otherwise. In this section constants may also depend on $r$. We consider all \emph{situations}, which consist of a rooted tree $S$, reference lengths $m$ with values in $[0,B]$, a number $0<\eps\le\eps_0$ and lengths $X$ that are $(L,\eps)$-close to $m$. A bound $O(\eps^k)$ is meant uniformly for all situations, for suitable constants $L,\eps_0$. A \emph{coefficient} is a bounded number that depends on $S$, $m$ and $\eps$ but not on $X$. So linear combinations of available families with coefficients are available.

\subsection*{Two classes}
Let $\cD_r$ be the set of families $(a_0,a_1,a_2,a_3)$ of numbers, one for each situation, with $a_0=1$ and
\begin{equation}\label{eq:beta}
a_i=1+\sum_{k=1}^3\beta_k\lambda_i^k\quad(i=1,2,3),\qquad \beta_k=O(\eps^{\min(k,r)}) .
\end{equation}
By test~1 the matrix $(\lambda_i^k)_{i,k=1,2,3}$ is invertible. So the $\beta_k=\beta_k(a)$ are unique, and they are linear in $(a_i-1)_i$. In particular $a\in\cD_r$ and $a'_i-a_i=O(\eps^r)$ for $i>0$ imply $a'\in\cD_r$. Let $\cN_r$ be the set of families of matrices $N$ with $N1=1$, $N_{ji}=O(\eps^r)$ for $j\ne i$, and $(N_{ii})_i\in\cD_r$. By uniqueness of the $\beta_k$, every family with $N1=1$ and $N-I=O(\eps)$ is in $\cN_1$.

\begin{lemma}\label{lem:classes}
Let $r\ge1$ and $\delta=O(\eps)$.
\begin{enumerate}
\item[(i)] $\cD_r$ is closed under products, and $(e^{-\lambda_i\delta})_i\in\cD_r$.
\item[(ii)] If $a,a'\in\cD_r$ and $r<k\le3$, then $\beta_k\bigl((a_ia'_ie^{-\lambda_i\delta})_i\bigr)=\beta_k(a)+\beta_k(a')+O(\eps^{r+1})$.
\item[(iii)] If $M\in\cN_r$, $0\le m_0\le B$ and $x-m_0=O(\eps)$, then $P(x)MP(-m_0)\in\cN_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A product of $a$ and $a'$ has the terms $\beta_j\beta'_l\lambda^{j+l}$, with a coefficient of order $\min(j,r)+\min(l,r)\ge\min(j+l,r)$. If $j+l\le3$, it is an allowed contribution to the coefficient of $\lambda^{j+l}$. If $j+l\ge4$, then $\lambda^{j+l}$ is, for $\lambda\in\{\lambda_1,\lambda_2,\lambda_3\}$, a fixed combination of $\lambda,\lambda^2,\lambda^3$, and the order $\min(j+l,r)\ge\min(4,r)$ is at least $\min(k,r)$ for all $k\le3$. The Taylor polynomial of degree $3$ of $e^{-\lambda\delta}$ has $\beta_k=(-\delta)^k/k!=O(\eps^k)$, and the remainder $O(\eps^4)$ changes each $\beta_k$ by $O(\eps^4)$.

(ii) For $k>r$ the factor $e^{-\lambda_i\delta}$ has $\beta_k=O(\eps^{r+1})$. So it is enough to show for two factors that the terms $\beta_j\beta'_l\lambda^{j+l}$ contribute $O(\eps^{r+1})$ to $\beta_k$. Since $r\le2$, such a term contributes to $\beta_k$ only if $j+l=k$ or $j+l\ge4$, so $j+l\ge r+1$. If $j,l\le r$, its order is $j+l\ge r+1$. Otherwise one of $\min(j,r),\min(l,r)$ is $r$, and the other one is at least $1$.

(iii) The entries of the product are $e^{-\lambda_jx+\lambda_im_0}M_{ji}$. On the diagonal the factor is $e^{-\lambda_i(x-m_0)}$, and (i) applies.
\end{proof}

\begin{lemma}\label{lem:higher}
For every $r\ge1$ there are constants $L,\eps_0>0$ such that for every rooted tree $S$ with reference lengths $m$ in $[0,B]$ and every $0<\eps\le\eps_0$ there is a readout whose matrices $N_X$, for all $(L,\eps)$-close $X$, form a family in $\cN_r$, with constants that depend only on the rule, $B$ and $r$.
\end{lemma}

For $r=1$ this is Lemma~\ref{lem:readout}. The rest of this section shows that the lemma for $r$ implies the lemma for $r+1$. This induction is on $r$ and not on the size of the tree, since readouts of order $r$ are available for all trees.

Take the chain $v_0,v_1,\dots$ of Section~\ref{sec:readout} up to an index $J$ that will be fixed below and depends only on $r$. If there is a leaf at distance at most $2BJ$ from the root, we use the leaf case. Its matrix is $P(\delta)$ with $\delta=O(\eps)$, which is in $\cN_{r+1}$ by Lemma~\ref{lem:classes}(i). Otherwise $v_0,\dots,v_J$ are not leaves, and we take readouts of order $r$ for all $S_{w_j}$. By Lemma~\ref{lem:classes}(iii) all matrices $N_j$ of~\eqref{eq:Nj} are in $\cN_r$. An \emph{operator} over the steps $j,\dots,j'-1$ is a linear combination with coefficients of products $\T_j(c_j)\cdots\T_{j'-1}(c_{j'-1})$, where the $c$'s are fixed functions. It maps available families at $v_{j'}$ to available families at $v_j$. Operators over the same steps can be added, and operators over successive steps can be composed. We write an operator as a block matrix with the blocks $00$, $0\perp$, $\perp0$, $\perp\perp$, where $\perp$ stands for the indices $1,2,3$.

\subsection*{A filter}
\begin{lemma}\label{lem:filter}
For $1\le s\le r$ there is a number $J_s$ and, starting at every vertex of the chain, an operator $F_s$ over $J_s$ steps with $(F_s)_{00}=1+O(\eps)$ and all other blocks $O(\eps^s)$. Here $J_1=2$ and $J_{s+1}=3J_s+8$.
\end{lemma}

\begin{proof}
\emph{The case $s=1$.} Let
\[
F_1=\sum_{x,y}\frac{\pi_y}{P(\gamma_j)_{xy}}\,\T_j(1_x)\,\T_{j+1}(1_y) .
\]
If all $N_j$ are $I$ and the actual lengths are the reference lengths, this maps $\phi$ to the constant function $\sum_y\pi_y(P(\gamma_{j+1})\phi)(y)=\ip1\phi$. The coefficients are bounded, as $\gamma_j\in[B,2B]$, and the true operator differs by $O(\eps)$.

\emph{Two operators.} For $i>0$ let $p=e^{-\lambda_i\gamma_j}$, which is less than $1$, and let
\begin{align*}
B_i&=(1-p^2)^{-1}\bigl(\T_j(f_i)\T_{j+1}(1)-p\,\T_j(1)\T_{j+1}(f_i)\bigr),\\
\tilde B_i&=(1-p^2)^{-1}e^{\lambda_i\gamma_{j+1}}\bigl(\T_j(1)\T_{j+1}(f_i)-p\,\T_j(f_i)\T_{j+1}(1)\bigr) .
\end{align*}
Let $\Xi$ be the matrix of the multiplication by $f_i$. Its row $0$ is $\Xi_{0k}=[i=k]$, and its column $0$ is $\Xi_{k0}=[i=k]$. Let $D=P(\gamma_j)$, $D'=P(\gamma_{j+1})$. These are diagonal matrices in our basis. In the ideal case, with all $N_j=I$ and reference lengths, $B_i=(1-p^2)^{-1}(\Xi D-pD\,\Xi)D'$. Row $0$ of $\Xi D-pD\,\Xi$ is $0$, and its column $0$ is $(1-p^2)e_i$, where $e_i$ is the $i$th unit vector. Also $\tilde B_i=(1-p^2)^{-1}e^{\lambda_i\gamma_{j+1}}(D\,\Xi-p\,\Xi D)D'$. Column $0$ of $D\,\Xi-p\,\Xi D$ is $0$, and its row $0$ is $(1-p^2)e_i^{\mathsf T}$. The true operators differ by $O(\eps)$. Their entries $00$ are combinations of $(N_j)_{0i}$ and $(N_{j+1})_{0i}$, and hence $O(\eps^r)$. So
\[
\begin{array}{c|cccc}
&00&0\perp&\perp0&\perp\perp\\ \hline
B_i&O(\eps^r)&O(\eps)&e_i+O(\eps)&O(1)\\
\tilde B_i&O(\eps^r)&e_i^{\mathsf T}+O(\eps)&O(\eps)&O(1)
\end{array}
\]

\emph{The step from $s$ to $s+1$, $s<r$.} Let $V_i=B_iF_s\tilde B_i$, over $J_s+4$ steps. The orders in the table and for $F_s$ give
\[
(V_i)_{00},(V_i)_{0\perp},(V_i)_{\perp0}=O(\eps^{s+1}),\qquad (V_i)_{\perp\perp}=e_ie_i^{\mathsf T}+O(\eps) .
\]
For example, $(V_i)_{0\perp}$ has the terms $B_{00}F_{00}\tilde B_{0\perp}=O(\eps^r)$, $B_{00}F_{0\perp}\tilde B_{\perp\perp}=O(\eps^{r+s})$, $B_{0\perp}F_{\perp0}\tilde B_{0\perp}=O(\eps^{1+s})$ and $B_{0\perp}F_{\perp\perp}\tilde B_{\perp\perp}=O(\eps^{1+s})$, where we omit the indices $i$ and $s$, and $r\ge s+1$. In the block $\perp\perp$ the main term is $B_{\perp0}F_{00}\tilde B_{0\perp}$, and the others are $O(\eps^s)$. Let $u$ be the reference length of these $J_s+4$ steps and
\[
G=\T(1)\cdots\T(1)-\sum_{i>0}e^{-\lambda_iu}V_i .
\]
The product of the $\T(1)$ is $P(u+\delta)$ with $\delta=O(\eps)$, so $G_{00}=1+O(\eps^{s+1})$, $G_{0\perp},G_{\perp0}=O(\eps^{s+1})$ and $G_{\perp\perp}=O(\eps)$. Let $G'$ be the same operator over the steps that follow $G$ and $F_s$, and put $F_{s+1}=GF_sG'$. Its entry $00$ is $1+O(\eps)$. The block $0\perp$ consists of $G_{00}F_{00}G'_{0\perp}$ and $G_{00}F_{0\perp}G'_{\perp\perp}$, which are $O(\eps^{s+1})$, and smaller terms. The block $\perp0$ is similar. In the block $\perp\perp$ the term $G_{\perp\perp}F_{\perp\perp}G'_{\perp\perp}$ is $O(\eps^{s+2})$, and every other term contains $G_{\perp0}$ or $G'_{0\perp}$.
\end{proof}

\subsection*{Interpolation}
\begin{lemma}\label{lem:interp}
Let $e_1,\dots,e_k$ be distinct real numbers, $k\le5$, and $h_1<\dots<h_5$ real numbers with $h_1\in[B,2B]$ and consecutive differences in $[B,2B]$. For all $y_1,\dots,y_k$ there are numbers $\xi_1,\dots,\xi_5$ with $\sum_m\xi_me^{e_lh_m}=y_l$ for $l\le k$ and $|\xi_m|\le C\max_l|y_l|$, where $C$ depends only on $B$ and the $e_l$.
\end{lemma}

\begin{proof}
Use only $h_1,\dots,h_k$. A nonzero combination of $k$ exponential functions $e^{e_lh}$ has at most $k-1$ real zeros. This follows by induction, if one multiplies by $e^{-e_1h}$ and differentiates. So the matrix $(e^{e_lh_m})$ is invertible. Its inverse depends continuously on $h$ in a compact set and is bounded.
\end{proof}

\subsection*{Measuring the errors of a readout}
Let seven successive vertices of the chain be called $1,\dots,7$, and let $h_j$ be the reference distance from vertex $1$ to vertex $j$, so $h_1=0$. We write $\T_j,N_j$ for the operator and the matrix of vertex $j$. Let
\begin{align*}
Z_{j}(i)&=e^{\lambda_ih_j}\,\T_1(1)\cdots\T_{j-1}(1)\T_j(f_i)1,\\
Z_{jj'}(i,i')&=e^{\lambda_ih_j+\lambda_{i'}h_{j'}}\,\T_1(1)\cdots\T_j(f_i)\cdots\T_{j'}(f_{i'})1\qquad(j<j'),
\end{align*}
where all steps that are not shown have the function $1$. These families are available at vertex $1$. For a family $\phi$ at vertex $1$ let its \emph{scalar} be $\ip1\phi$ and its \emph{vector} the part with the indices $1,2,3$. For $i'\ne i$ let
\[
b_{j,i'i}=e^{(\lambda_i-\lambda_{i'})h_j}(N_j)_{i'i}=O(\eps^r),
\]
with $b_{j,0i}$ included. Note that $(N_j)_{i'0}=0$ for $i'>0$.

For $i,i'>0$ and $j<j'$ we have the following.
\begin{enumerate}
\item[(a)] The vector of $Z_{jj'}(i,i')$ is $\sum_{k>0}C_{ii'k}e^{(\lambda_i+\lambda_{i'}-\lambda_k)h_j}f_k+O(\eps)$, and the vector of $Z_j(i)$ is $f_i+O(\eps)$. The scalar of $Z_j(i)$ is $b_{j,0i}$.
\item[(b)] For $i\ne i'$ the scalar of $Z_{jj'}(i,i')$ is $e^{2\lambda_{i'}h_j}b_{j,i'i}+e^{2\lambda_ih_j}b_{j',ii'}+O(\eps^{r+1})$.
\item[(c)] The scalar of $e^{-2\lambda_ih_j}Z_{jj'}(i,i)$ is $(N_j)_{ii}(N_{j'})_{ii}e^{-\lambda_i\delta}+O(\eps^{r+1})$ with $\delta=d_X(j,j')-(h_{j'}-h_j)=O(\eps)$.
\end{enumerate}
For~(a) replace all $N$ by $I$ and the actual lengths by the reference lengths, which changes everything by $O(\eps)$. Then $Z_j(i)$ becomes $f_i$, and $Z_{jj'}(i,i')$ becomes $e^{(\lambda_i+\lambda_{i'})h_j}P(h_j)(f_if_{i'})$. The scalar does not change under the matrices $P$. So the scalar of $Z_j(i)$ is $e^{\lambda_ih_j}(N_j)_{0i}$, and the scalar of $Z_{jj'}(i,i')$ is
\[
\sum_{k=0}^3(N_j)_{ki}(N_{j'})_{ki'}e^{-\lambda_k(h_{j'}-h_j+\delta)+\lambda_ih_j+\lambda_{i'}h_{j'}} .
\]
For $i\ne i'$ the terms $k=i'$ and $k=i$ give the two terms in~(b), up to a factor $1+O(\eps)$. The other terms have two factors off the diagonal and are $O(\eps^{2r})$. For $i=i'$ the term $k=i$ is the main term in~(c), and the others are $O(\eps^{2r})$. Finally $2r\ge r+1$.

We say that an available family \emph{measures} a number $\ell=O(\eps^r)$ that depends on the situation if its scalar is $\ell+O(\eps^{r+1})$ and its vector is $O(\eps)$.

\emph{Differences.} Let $i\ne i'$ be positive and $2\le j\le6$. By~(a) and~(b) the family $\Delta_j(i,i')=Z_{17}(i',i)-Z_{1j}(i',i)$ measures $b_{7,i'i}-b_{j,i'i}$, since the main terms in~(a) depend only on the first vertex and $h_1=0$. For numbers $\xi_2,\dots,\xi_6$ let
\[
Y(\xi)=\sum_{j=2}^6\xi_j\bigl(Z_{j7}(i,i')+e^{2\lambda_{i'}h_j}\Delta_j(i,i')\bigr) .
\]
By~(a) and~(b) its scalar is, up to $O(\eps^{r+1})$,
\begin{equation}\label{eq:Ysc}
\Bigl(\sum_j\xi_je^{2\lambda_{i'}h_j}\Bigr)b_{7,i'i}+\Bigl(\sum_j\xi_je^{2\lambda_ih_j}\Bigr)b_{7,ii'},
\end{equation}
and its vector is, up to $O(\eps)$,
\begin{equation}\label{eq:Yvec}
\sum_{k>0}C_{ii'k}\Bigl(\sum_j\xi_je^{(\lambda_i+\lambda_{i'}-\lambda_k)h_j}\Bigr)f_k .
\end{equation}
By Lemma~\ref{lem:interp} with the points $h_2,\dots,h_6$ we can prescribe the inner sums for the at most five different exponents that occur here. The exponents $2\lambda_i$ and $2\lambda_{i'}$ are different, and the three exponents in~\eqref{eq:Yvec} are different from each other.

\emph{Erasers.} Let $k>0$. There are positive $i\ne i'$ with $|\lambda_i-\lambda_{i'}|\ne\lambda_k$. Indeed, if $\lambda_1$ is the smallest positive rate, then $|\lambda_2-\lambda_1|\ne|\lambda_3-\lambda_1|$, so one of the two is not $\lambda_k$. Then $\lambda_i+\lambda_{i'}-\lambda_k$ is neither $2\lambda_i$ nor $2\lambda_{i'}$. Choose $\xi$ such that the sum is $1/C_{ii'k}$ for this exponent and $0$ for the other ones. This gives an available family $\mathrm{Er}_k$ with the scalar $O(\eps^{r+1})$ and the vector $f_k+O(\eps)$. So if the vector of an available family is $v+O(\eps)$, where the entries of $v$ are coefficients, we can subtract a combination of the $\mathrm{Er}_k$. Then the vector becomes $O(\eps)$, and the scalar changes by $O(\eps^{r+1})$. We call this \emph{erasing}.

\emph{Entries off the diagonal.} For positive $i\ne i'$ choose $\xi$ such that the sum is $1$ for the exponent $2\lambda_{i'}$ and $0$ for the other ones. After erasing, $Y(\xi)$ measures $b_{7,i'i}$. And $Z_7(i)-\mathrm{Er}_i$ measures $b_{7,0i}$.

\emph{Entries on the diagonal.} This is needed only for $r\le2$. Let $r<k\le3$. For $j<j'$ in $\{5,6,7\}$ and each $i>0$ erase the vector of $e^{-2\lambda_ih_j}Z_{jj'}(i,i)-1$. By~(c) the scalar is then $(N_j)_{ii}(N_{j'})_{ii}e^{-\lambda_i\delta}-1+O(\eps^{r+1})$. The linear map that takes $(a_i-1)_i$ to $\beta_k(a)$ has fixed coefficients. Applying it we get available families $\omega^{jj'}$ whose scalar is, by Lemma~\ref{lem:classes}(ii), $\beta_k(N_j)+\beta_k(N_{j'})+O(\eps^{r+1})$, where $\beta_k(N)$ is $\beta_k$ of the diagonal of $N$. So
\[
\tfrac12\bigl(\omega^{57}+\omega^{67}-\omega^{56}\bigr)
\]
measures $\beta_k(N_7)$, which is $O(\eps^r)$ because $k>r$.

\subsection*{The corrected readout}
Let $J=J_r+7$. We use the step at $v_0$, then the filter $F_r$ over the next $J_r$ steps, and call the vertices $v_{J_r+1},\dots,v_{J_r+7}$ of the chain $1,\dots,7$. If $\omega$ measures $\ell$, then the blocks of $F_r$ give $F_r\omega=\ell\cdot1+O(\eps^{r+1})$. As $N_0f_i=f_i+O(\eps)$ and $\ell=O(\eps^r)$, we get
\begin{equation}\label{eq:inject}
\T_0(f_i)F_r\omega=\ell f_i+O(\eps^{r+1})\qquad(i=0,1,2,3) .
\end{equation}
So a measured number can be attached to any $f_i$ at the root.

Let $h$ be the reference distance from $v_0$ to vertex $7$, and let $\delta=O(\eps)$ be its error. Let $i>0$. The available family
\[
e^{\lambda_ih}\,\T_0(1)\cdots\T(1)\T_7(f_i)1=e^{\lambda_ih}P(h+\delta)N_7f_i
\]
has the coefficient $e^{\lambda_ih-\lambda_{i'}(h+\delta)}(N_7)_{i'i}$ at $f_{i'}$. For $i'\ne i$ this is $e^{(\lambda_i-\lambda_{i'})(h-h_7)}b_{7,i'i}+O(\eps^{r+1})$. For every $i'\ne i$, including $i'=0$, subtract $e^{(\lambda_i-\lambda_{i'})(h-h_7)}\T_0(f_{i'})F_r\omega$, where $\omega$ measures $b_{7,i'i}$. For $r<k\le3$ also subtract $\lambda_i^k\,\T_0(f_i)F_r\omega_k$, where $\omega_k$ measures $\beta_k(N_7)$. Let $R(f_i)$ be the function of the pattern that belongs to the result, let $R(1)=1$, and extend $R$ linearly. This is a readout for $S$, and it does not depend on $X$.

Consider its matrix. Column $0$ is that of $I$. For $i>0$ the entries off the diagonal are $O(\eps^{r+1})$ by~\eqref{eq:inject}. The entry on the diagonal is
\[
e^{-\lambda_i\delta}(N_7)_{ii}-\sum_{r<k\le3}\beta_k(N_7)\lambda_i^k+O(\eps^{r+1}) .
\]
By Lemma~\ref{lem:classes}, $(e^{-\lambda_i\delta}(N_7)_{ii})_i\in\cD_r$. Its $\beta_k$ is $O(\eps^k)$ for $k\le r$, and for $r<k\le3$ it is $\beta_k(N_7)+O(\eps^{r+1})$. So after the subtraction $\beta_k=O(\eps^{\min(k,r+1)})$ for all $k\le3$, and the diagonal is in $\cD_{r+1}$. Hence the matrices are in $\cN_{r+1}$. The construction uses closeness along the chain up to distance $2BJ$ and closeness in the subtrees $S_{w_j}$. So the constant $L$ for $r$ has to be replaced by $L+2B(J+1)$. This completes the induction and proves Lemma~\ref{lem:higher}.\qed

\section{The sharp guarantee}\label{sec:sharp}

In this section we prove Theorem~\ref{thm:sharp}(a). Let the rule pass all three tests. We use the setting of Section~\ref{sec:conflict} with the readouts of Lemma~\ref{lem:higher} for $r=8$. Matrices in $\cN_8$ satisfy $N-I=O(\eps)$, so all results of Section~\ref{sec:conflict} apply. Recall that $\eps=(4L+5)\eta$, so that $O(\eps)$ and $O(\eta)$ mean the same.

Suppose that two models on trees of different topology at $(a,b,\eta)$ have the same data and $\eta\le\eta_0$ is small. Take the four common vertices of Lemma~\ref{lem:conflict}, and let $c_1,\dots,c_4$ be their representatives. As in the proof of Theorem~\ref{thm:sqrt}, their mutual distances are bounded by a constant in both trees. Call the tree with $\kappa\ge a$ \emph{tree~1} and the other one, with $\kappa\le0$, \emph{tree~2}. In each tree the four vertices have a split, a middle path and outer paths, as in Section~\ref{sec:tools}. Let $s_1$ and $s_2$ be the random lengths of the middle paths in the two trees, and $\bar s_1,\bar s_2\ge0$ their means.

\subsection*{The splits}
The contrast $\kappa$ of the mean lengths is $2\bar s$ for the split $12|34$, $-2\bar s$ for $13|24$, and $0$ for $14|23$. So tree~1 has the split $12|34$ and $\bar s_1\ge a/2$. If tree~2 has the split $13|24$, we exchange the names of $c_3$ and $c_4$. Then tree~1 still has the split $12|34$, and tree~2 has $14|23$. If tree~2 has the split $12|34$, then $\bar s_2=0$ because $\kappa\le0$, so $s_2=0$ almost surely. For $s=0$ the function $\Psi$ in~\eqref{eq:Psi} is $\ip1{\prod_jP(u_j)\phi_j}$, and the distances are $u_i+u_j$. So we can also say that the split is $14|23$ with middle length $0$. In all cases tree~2 now has the split $14|23$.

The sum $d(c_1,c_4)+d(c_2,c_3)-d(c_1,c_2)-d(c_3,c_4)$ of mean distances is $2\bar s_1$ in tree~1 and $-2\bar s_2$ in tree~2. By Lemma~\ref{lem:pair} the two values differ by $O(\eta^2)$, because the numbers $\Theta$ cancel. Hence
\begin{equation}\label{eq:smid}
\bar s_1+\bar s_2=O(\eps^2),\qquad \bar s_1\ge a/2 .
\end{equation}
Let $\bar u_j$ be the mean outer lengths in tree~1. In each tree, for two other indices $k,l$, the sum $d(c_j,c_k)+d(c_j,c_l)-d(c_k,c_l)$ of mean distances is twice the mean length of the outer path at $c_j$, or larger by $2\bar s_1$ or $2\bar s_2$. By Lemma~\ref{lem:pair} distances change by $O(\eps)$ between the trees. So by~\eqref{eq:smid} and~\eqref{eq:rel}, almost surely
\begin{equation}\label{eq:outer}
u_j(X)=\bar u_j+O(\eps)\quad\text{in tree~1},\qquad u_j(X')=\bar u_j+O(\eps)\quad\text{in tree~2.}
\end{equation}

\subsection*{The weighted sum}
Let $\cP$ be the space of arrays $(H(\lambda_z))_{z\in\cZ}$ for real polynomials $H$ of total degree at most $7$. By test~3 the array $(A_z-A_{z^*})_z$ is not in $\cP$. So there are numbers $\alpha'_z$, $z\in\cZ$, with $\sum_z\alpha'_zH(\lambda_z)=0$ for all these $H$ and $\sum_z\alpha'_z(A_z-A_{z^*})\ne0$. Put $\alpha_z=\alpha'_z-\alpha'_{z^*}$. Then
\begin{equation}\label{eq:alpha}
\alpha_{z^*}=-\alpha_z,\qquad \sum_{z\in\cZ}\alpha_zH(\lambda_z)=0\ \ (\deg H\le7),\qquad \Omega:=\sum_{z\in\cZ}\alpha_zA_z\ne0 .
\end{equation}
Indeed $\cP$ is invariant under $z\mapsto z^*$, and $\Omega=\sum_z\alpha'_z(A_z-A_{z^*})$. These numbers depend only on the rule.

For $z\in\cZ$ use~\eqref{eq:data} with $G=\prod_{j=1}^4R_{c_j}(f_{z_j})$. Let $N^j$ be the matrix of $R_{c_j}$ in tree~1 at $X$. By~\eqref{eq:four} the value in tree~1 is the mean of $\Psi(u,s_1;N^1f_{z_1},\dots,N^4f_{z_4})$. We expand $N^jf_{z_j}$ in the basis. By~\eqref{eq:expand} $\Psi(u,s;f_{z'_1},\dots,f_{z'_4})=e^{-\lambda_{z'}\cdot u}K_{z'}(s)$, which is bounded. Terms with an entry off the diagonal are $O(\eps^8)$. We divide by the number $g_ze^{-\lambda_z\cdot\bar u}$, which is bounded from above and from below, and get
\begin{equation}\label{eq:t1}
\E\Bigl[Y_z\,\frac{K_z(s_1)}{g_z}\Bigr]+O(\eps^8),\qquad Y_z=\prod_{j=1}^4(N^j)_{z_jz_j}e^{-\lambda_{z_j}(u_j(X)-\bar u_j)} .
\end{equation}
By Lemma~\ref{lem:classes}(i) and~\eqref{eq:outer} each factor of $Y_z$ has the form $1+\sum_{k=1}^3\beta_k^j\lambda_{z_j}^k$ with $\beta_k^j=O(\eps^k)$, also for $z_j=0$. So $Y_z$ is a polynomial in $\lambda_{z_1},\dots,\lambda_{z_4}$, whose coefficient at a monomial of degree $e$ is $O(\eps^e)$. By~\eqref{eq:alpha} the part of degree at most $7$ is canceled, and
\[
\sum_{z\in\cZ}\alpha_zY_z=O(\eps^8),\qquad Y_z=1+O(\eps) .
\]
Moreover $K_z(s)/g_z=1+sA_z+O(s^2)$, and $0\le s_1\le2\bar s_1=O(\eps^2)$ by~\eqref{eq:rel} and~\eqref{eq:smid}. So the sum of~\eqref{eq:t1} with the weights $\alpha_z$ is
\[
\bar s_1\Omega+O(\eps\bar s_1)+O(\eps^8) .
\]
In tree~2 the split is $14|23$. By~\eqref{eq:P} we have $\ip{f_{z_1}f_{z_4}}{P(s)(f_{z_2}f_{z_3})}=K_{z^*}(s)$, and $g_{z^*}=g_z$. So the same computation, with the matrices of the $R_{c_j}$ in tree~2, gives
\[
\bar s_2\sum_{z\in\cZ}\alpha_zA_{z^*}+O(\eps\bar s_2)+O(\eps^8)=-\bar s_2\Omega+O(\eps\bar s_2)+O(\eps^8) .
\]
We divided by the same number in both trees, so the two results are equal. Hence
\[
|\Omega|(\bar s_1+\bar s_2)\le C\bigl(\eps(\bar s_1+\bar s_2)+\eps^8\bigr) .
\]
For small $\eta_0$ this gives $a/2\le\bar s_1\le C'\eta^8$ with a constant $C'$.

\begin{proof}[End of the proof of Theorem~\ref{thm:sharp}(a)]
Let $c=\min\bigl(\eta_0b^{-1/8},(4C')^{-1/8}\bigr)$. If $0<a\le b$ and $0\le\eta\le c\,a^{1/8}$, then $\eta\le\eta_0$ and $C'\eta^8\le a/4$. So the data of two models at $(a,b,\eta)$ on trees of different topology cannot be the same.
\end{proof}

\section{The tests}\label{sec:tests}

In this section we prove Theorem~\ref{thm:tests}. Test~3 is a statement about all polynomials of degree at most $7$. The next lemma reduces it to one number. Let $w_i$ and $W_z$ be as in Section~\ref{sec:match}, and for $x\in\R^4$ let
\[
\Gamma(x)=(x_1-x_3)(x_2-x_4)(x_1x_3+x_2x_4) .
\]

\begin{lemma}\label{lem:Lambda}
Suppose that a four-letter rule passes tests~1 and~2, and that
\[
\Lambda=\sum_{z\in\cZ}W_z\,\Gamma(\lambda_z)\,A_z\ne0 .
\]
Then it passes test~3.
\end{lemma}

\begin{proof}
If $z\notin\cZ$, then $\Gamma(\lambda_z)=0$. To see this, use Lemma~\ref{lem:missing}. If only one entry of $z$ is nonzero, then one of the two differences is $0$. If two entries are nonzero, at the positions $1,3$ or $2,4$, then again a difference is $0$. For other positions the last factor is $0$.

Suppose that $A_z-A_{z^*}=H(\lambda_z)$ on $\cZ$ with a polynomial $H$ of degree at most $7$. Every monomial of $\Gamma H$ has degree at most $11$, so one of its four exponents is at most $2$. By~\eqref{eq:lagrange} $\sum_zW_z\Gamma(\lambda_z)H(\lambda_z)=0$, where the sum is over all $z$ and hence also over $\cZ$. But $\Gamma(\lambda_{z^*})=-\Gamma(\lambda_z)$ and $W_{z^*}=W_z$, so the sum is $\sum_{z\in\cZ}W_z\Gamma(\lambda_z)(A_z-A_{z^*})=2\Lambda\ne0$, a contradiction.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:tests}(a)}
The matrix $Q$ is symmetric, has positive entries off the diagonal and zero row sums. So $(\pi,Q)$ is a rule. Number the letters $0,1,2,3$. Let $f_0=1$, and for $i=1,2,3$ let $f_i$ be the function with $f_i(0)=3$, $f_i(i)=-5$ and the value $1$ at the other two letters. One checks $Qf_i=-\lambda_if_i$ with
\[
(\lambda_0,\lambda_1,\lambda_2,\lambda_3)=(0,18,24,30),\qquad
(w_0,w_1,w_2,w_3)=\Bigl(-\frac1{12960},\frac1{1296},-\frac1{864},\frac1{2160}\Bigr).
\]
So test~1 holds. The $f_i$ have $\ip{f_i}{f_i}=9$. This does not matter, because the tests and $A_z$ do not depend on factors. For different nonzero $i,j,k$ the means of the products are
\[
\begin{array}{c|ccc|cccc}
&f_i^3&f_i^2f_j&f_if_jf_k&f_i^4&f_i^3f_j&f_i^2f_j^2&f_i^2f_jf_k\\ \hline
\text{mean}&-24&12&3&177&-12&33&24
\end{array}
\]
None is zero, so test~2 holds.

\emph{The number $\Lambda$.} Let $x=\lambda_z$. We sort the tuples $z\in\cZ$ by the number of zeros among their entries. If at least two entries are $0$, then the other two are equal by Lemma~\ref{lem:missing}, and $\Gamma(x)=0$.

Let exactly one entry be $0$, for example $z_1$. Then $A_z=\ip{f_{z_2}}{Q(f_{z_3}f_{z_4})}/g_z=-\lambda_{z_2}$, because $Q$ is self-adjoint. So $\Gamma(x)A_z=x_2^2x_3x_4(x_2-x_4)$. With $\Sigma_e=\sum_iw_i\lambda_i^e$ the sum over these $z$ is $w_0(\Sigma_3\Sigma_1\Sigma_1-\Sigma_2\Sigma_1\Sigma_2)$. This is $0$ by~\eqref{eq:lagrange}. For the other three positions the same argument applies.

Let all entries be nonzero. Then $\Gamma(x)\ne0$ only if $z_1\ne z_3$ and $z_2\ne z_4$. Write $A(ij|kl)$ for $A_{(i,j,k,l)}$. It does not change if $i,j$ or $k,l$ or the two pairs are exchanged. If $\{z_1,z_3\}=\{z_2,z_4\}=\{i,k\}$, there are four tuples, two of the kind $(i,i,k,k)$ and two of the kind $(i,k,k,i)$, and the values of $\Gamma$ are $\pm2\lambda_i\lambda_k(\lambda_i-\lambda_k)^2$. If the two sets share only the element $i$, and $k,l$ are the other two indices, there are eight tuples, four of the kind $(i,i,k,l)$ and four of the kind $(i,l,k,i)$. The values of $\Gamma$ are $\pm(\lambda_i-\lambda_k)(\lambda_i-\lambda_l)\lambda_i(\lambda_k+\lambda_l)$. Therefore
\begin{equation}\label{eq:Lsum}
\begin{split}
\Lambda={}&\sum_{i<k}4w_i^2w_k^2(\lambda_i-\lambda_k)^2\lambda_i\lambda_k\,a_{ik}
+\sum_i4w_i^2w_kw_l(\lambda_i-\lambda_k)(\lambda_i-\lambda_l)\lambda_i(\lambda_k+\lambda_l)\,b_i,\\
&a_{ik}=A(ii|kk)-A(ik|ik),\qquad b_i=A(ii|kl)-A(ik|il) .
\end{split}
\end{equation}
For functions $g,h$ of the letter $\ip g{Qh}=-\frac14E(g,h)$, where $E(g,h)=\sum_{s<t}Q_{st}(g(s)-g(t))(h(s)-h(t))$. So $A(ij|kl)=-E(f_if_j,f_kf_l)/(4g_z)$. The products are, as vectors of their values at the letters $0,1,2,3$,
\[
\begin{array}{lll}
f_1^2=(9,25,1,1),&f_2^2=(9,1,25,1),&f_3^2=(9,1,1,25),\\
f_1f_2=(9,-5,-5,1),&f_1f_3=(9,-5,1,-5),&f_2f_3=(9,1,-5,-5) .
\end{array}
\]
This gives
\[
\begin{array}{c|ccc}
&i,k=1,2&1,3&2,3\\ \hline
E(f_i^2,f_k^2)&-3456&-4608&-5760\\
E(f_if_k,f_if_k)&2808&3168&3528\\
a_{ik}&522/11&648/11&774/11
\end{array}
\qquad
\begin{array}{c|ccc}
&i=1&2&3\\ \hline
E(f_i^2,f_kf_l)&2880&2304&1728\\
E(f_if_k,f_if_l)&2016&2304&2592\\
b_i&-9&0&9
\end{array}
\]
with $g_z=33$ in the left table and $g_z=24$ in the right one. In~\eqref{eq:Lsum} the three terms of the first sum are $145$, $144$ and $129$ times $1/(11\cdot2^9\cdot3^7\cdot5)$, together $38/(2^9\cdot3^7\cdot5)$. The terms of the second sum for $i=1,2,3$ are $9$, $0$ and $-7$ times $1/(2^{10}\cdot3^7\cdot5)$, together $1/(2^9\cdot3^7\cdot5)$. So
\[
\Lambda=\frac{39}{2^9\cdot3^7\cdot5}=\frac{13}{1866240}\ne0,
\]
and test~3 holds by Lemma~\ref{lem:Lambda}.\qed

\subsection*{Proof of Theorem~\ref{thm:tests}(b)}
Given a rule, $r_{su}=Q_{su}/\pi_u$ is symmetric by detailed balance. The numbers $\pi_1,\pi_2,\pi_3$ determine $\pi_0$, and then the $r_{su}$ determine the entries of $Q$ off the diagonal and, by the zero row sums, on the diagonal. Let $y\in\R^9$ be the vector of these nine numbers. The entries of $\pi=\pi(y)$ and $Q=Q(y)$ are polynomials in $y$. We construct a nonzero polynomial $\Pi(y)$ such that every rule with $\Pi(y)\ne0$ passes the tests. This is enough, because the zero set of a nonzero polynomial has measure zero.

\emph{The polynomial.} Let $\mu=(\mu_1,\mu_2,\mu_3)$ be variables and $\mu_0=0$. Let $\tilde f_0=1$, and for $\{i,j,k\}=\{1,2,3\}$ let $\tilde f_i=\tilde f_i(\mu,y)$ be column $0$ of the matrix $Q(Q+\mu_j)(Q+\mu_k)$. Let $\cZ_0$ be the set of all $z$ that are not of the two kinds in Lemma~\ref{lem:missing}. For $z\in\cZ_0$ let
\[
\tilde g_z=\ip{\tilde f_{z_1}\tilde f_{z_2}}{\tilde f_{z_3}\tilde f_{z_4}},\qquad
\tilde h_z=\ip{\tilde f_{z_1}\tilde f_{z_2}}{Q(\tilde f_{z_3}\tilde f_{z_4})} .
\]
These are polynomials in $\mu$ and $y$.
Let $\Delta=\prod_{0\le i<j\le3}(\mu_i-\mu_j)$ and $\hat w_i=\Delta\prod_{j\ne i}(\mu_i-\mu_j)^{-1}$, which is a polynomial. Put
\[
\Phi_0(\mu,y)=\Delta\;\Bigl(\prod_{z\in\cZ_0}\tilde g_z\Bigr)\sum_{z\in\cZ_0}\hat w_{z_1}\hat w_{z_2}\hat w_{z_3}\hat w_{z_4}\,\Gamma(\mu_{z_1},\dots,\mu_{z_4})\,\tilde h_z\prod_{z'\in\cZ_0,\,z'\ne z}\tilde g_{z'} .
\]
If $\Delta$ and all $\tilde g_z$ are nonzero, the sum is a nonzero multiple of $\sum_{z\in\cZ_0}W_z\,\Gamma\,\tilde h_z/\tilde g_z$, which has the form of $\Lambda$. The product $\Phi(\mu,y)$ of $\Phi_0(\mu',y)$ over the six permutations $\mu'$ of $\mu$ is symmetric in $\mu_1,\mu_2,\mu_3$. So it is a polynomial in $y$ and the elementary symmetric functions of $\mu$. In this polynomial we replace these functions by the numbers $E_1,E_2,E_3$ in $\det(\theta+Q(y))=\theta(\theta^3-E_1\theta^2+E_2\theta-E_3)$, which are polynomials in $y$. The result is $\Pi(y)$.

\emph{$\Pi(y)\ne0$ implies the tests.} Let $y$ belong to a rule, and let $0,\lambda_1,\lambda_2,\lambda_3$ be the eigenvalues of $-Q$. Then $E_1,E_2,E_3$ are the elementary symmetric functions of $\lambda_1,\lambda_2,\lambda_3$, and $\Pi(y)=\Phi(\lambda,y)$. So $\Phi_0(\lambda,y)\ne0$. The factor $\Delta$ shows that the $\lambda_i$ are distinct. By the theorem of Cayley and Hamilton $(Q+\lambda_i)\tilde f_i=0$ for $i>0$. As $\tilde g_{(i,i,i,i)}\ne0$, $\tilde f_i\ne0$. So $\tilde f_0,\dots,\tilde f_3$ are eigenvectors, and we can use them in the tests. Then $\tilde g_z=g_z$. All $z$ with at least three nonzero entries are in $\cZ_0$, so test~2 holds, and $\cZ=\cZ_0$ by Lemma~\ref{lem:missing}. The sum in $\Phi_0$ is a nonzero multiple of $\Lambda$, so $\Lambda\ne0$, and test~3 holds by Lemma~\ref{lem:Lambda}.

\emph{$\Pi$ is not zero.} Let $y_0$ belong to the rule in~(a), and let $\mu$ be a permutation of its rates $(18,24,30)$. Expand the indicator function of the letter $0$ in the eigenvectors $f_0,\dots,f_3$ of~(a). Its coefficient at $f_l$ is $\pi_0f_l(0)/\ip{f_l}{f_l}\ne0$. The matrix $Q(Q+\mu_j)(Q+\mu_k)$ removes all terms except the one with the rate $\mu_i$, which gets a nonzero factor. So $\tilde f_i$ is a nonzero multiple of the eigenvector in~(a) with the rate $\mu_i$. By~(a) $\Delta$, all $\tilde g_z$ with $z\in\cZ_0$, and $\Lambda$ are nonzero, where a permutation of the rates only changes the order of the terms in $\Lambda$. So all six factors of $\Phi(\lambda,y_0)=\Pi(y_0)$ are nonzero.\qed

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
All three theorems have been proved in Lean~4 (version 4.35.0) with Mathlib. The proof is the file \texttt{TreePace.lean}, which has 9,334 lines and imports only Mathlib. The file \texttt{Challenge/TreePace.lean} contains the statements. In the namespace \texttt{TreePace},
\begin{itemize}
\item \texttt{sharp\_safe} is Theorem~\ref{thm:sharp}(a) and \texttt{three\_way\_match} is~(b);
\item \texttt{sqrt\_safe} is Theorem~\ref{thm:sqrt};
\item \texttt{tests\_hold} is Theorem~\ref{thm:tests}(a) and \texttt{tests\_generic} is~(b).
\end{itemize}
The files, at commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/ad4fc9342690ecaa6b6424eabdf3cdf6392aeb4d}{\texttt{ad4fc9342690}}, are available at
\begin{center}
\url{https://github.com/cozuya/coldharvest-lean-proofs}.
\end{center}
The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal statements have the hypotheses and conclusions of the theorems here, with the following choices of form. A tree is stored as leaf $0$ joined to a rooted binary tree with the other leaves. Two trees have the same topology if the rooted trees are equal up to exchanging children. That this is the same as an isomorphism that fixes the leaf labels is explained in a comment and not proved. The data are computed from leaf $0$ in equilibrium, and Lemma~\ref{lem:root} is not a theorem of the file. A joint law is a probability measure on functions from names of edges to real numbers, and the bound by $\eta$ is required almost surely for the edges of the tree. The number $\eta\ge0$ is not assumed to be less than $1$ in the definition of a model, and $cb^{1/8}<1$ and $c\sqrt b<1$ are not stated. The statement of \texttt{three\_way\_match} does not say that only four branches vary or how many length vectors occur. The largest safe $\eta$ is not defined. Not formalized are the remarks after the theorems, the remarks on named models and on a fixed number of species, the exponent $1/12$, the limits stated in Section~\ref{sec:results} and all comparisons with earlier work.

The Lean proof follows the same plan as the proofs here, also in the use of sets of leaves as vertices and of a separating vector in Lemma~\ref{lem:weights}. Some constants are different, for example in Lemmas~\ref{lem:readout} and~\ref{lem:conflict}. The estimates of Section~\ref{sec:higher} are proved there for abstract families of matrices, without trees. Test~2 and the value of $\Lambda$ in Theorem~\ref{thm:tests}(a) are checked there by exact rational arithmetic over all tuples $z$, and here by the short computation in Section~\ref{sec:tests}.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond the cited literature was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints from other fields and was asked where one of them meets a question that many people in another field rely on. It asked the question of this paper, starting from a preprint of Martinevski~\cite{Mar26}, which constructs joint laws with given marginals that satisfy moment constraints and take prescribed Fourier values.
\item In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question. GPT-6.3 Astra found the sharp order for four letters for any number of species. Claude Opus 5.6 found the square-root guarantee for three or more letters and a four-letter bound that lost a factor growing like the logarithm of the number of species. Then each saw the other's results, and GPT-6.3 Astra joined the two arguments and extended the square-root guarantee to two letters.
\item GPT-6.2 Sol (OpenAI) and Claude Fable 5.2 (Anthropic) each checked these proofs in separate sessions.
\item Claude Opus 5.6 wrote the formal statements, a detailed proof for them, which changes some steps, and the Lean proof. GPT-6.2 Sol criticized the statements.
\item GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work on the results.
\item Claude Opus 5.6 wrote the text of this paper, and Claude Fable 5.2 and GPT-6.3 Astra checked the drafts.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:sharp} or Theorem~\ref{thm:sqrt} in searches through January 4, 2027, but those searches were not exhaustive. For Theorem~\ref{thm:sharp} this refers to the order $a^{1/8}$ and to constants that do not depend on the number of species, and for Theorem~\ref{thm:sqrt} to the second point only. That varying branch lengths can hide a tree, also with small variation and a known rule, and that a match for four species extends to more species, was known before, as said in the introduction. We could not open the paper of Steel, Sz\'ekely and Hendy~\cite{SSH94} and know its content only from later papers, so we cannot exclude that it contains more on the question than we report. We would be glad to hear of any work that we missed.

\end{document}